\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Code tensors after contraction. Arithmetic circuits and low-rank terms across many cuts},
 pdfauthor={William Bergamo},pdfsubject={Research preprint. Study 011, version 3. Not peer reviewed. Partial Lean verification.}}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ov}{\operatorname{ov}}
\newcommand{\prc}{\mathcal P}
\newcommand{\eps}{\varepsilon}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\A}{\mathcal A}

\newcommand{\B}{\mathcal B}
\newcommand{\supp}{\operatorname{supp}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\thispagestyle{plain}
\begin{center}

  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 011 \quad / \quad RESEARCH PREPRINT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Code tensors after contraction\par}
  \vspace{1.5mm}
  {\large\color{ink} Arithmetic circuits and low-rank terms across many cuts\par}
  \vspace{4mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 30 December 2026 \quad / \quad Version 3\par}
\end{center}
\begin{abstract}
Let every choice of $r$ positions of a length-$2r$ code display
each possible tuple exactly once. Sum out $r-t$ positions of the
indicator with arbitrary complex product weights. We bound how well
the remaining array can be matched by coefficients of arithmetic
circuits over $\C$. Put $q=2^{2h}$, $r=\lfloor\sqrt h\rfloor$ and
fix $A\ge1$ and $0<\eps<1/2$. For sufficiently large $h,t$ with
$t\le r$, a sum of $q^{ct}$ circuits of at most $q^A$ products each
has normalized entrywise absolute overlap at most $q^{-ct}$, for
some $c>0$. We can add one circuit of
at most $q^{(1/2-\eps)\sqrt{2t}}$ products and a separate matrix
of rank at most $q^{1-\eps}$ for \emph{each} nonempty proper cut, with overlap
at most $q^{-c/\sqrt{\ln(2t)}}$. Some cuts allow larger ranks.
The denominator uses the norm of the whole sum, and the estimates
persist under limits. We use \emph{Arithmetic tensor geometry} and
the three-part circuit decomposition of Zhu and Ren. Choosing
among small circuits before encoding their letters lets us retain
both circuit budgets in a single comparison.
\end{abstract}

\noindent\textit{Review status.} This preprint has not been peer reviewed.
Selected arguments have Lean proofs. The main spectral comparison and
the analytic applications are written arguments. Section~\ref{sec:status}
specifies the boundary of the formal verification.

\section{What survives when letters are summed out?}\label{sec:start}
Write down the nine words
\[
             (a,b,a+b,a-b),\qquad a,b\in\F_3.
\]
Every pair of positions displays every pair of letters once. Give the
first position weights $u_0,u_1,u_2$ with $\sum_a|u_a|^2=1$ and sum it
out. The resulting array has value $u_a$ at $(b,a+b,a-b)$ and zero
elsewhere. Each of its three slices at a fixed $b$ has squared norm one.
The same is true with either of the other two positions fixed. So even
if almost all the weight sits on a single $a$, every surviving position
still sees a uniform share of the squared mass.

Now allow a competitor to add, for example, a function of $b$ times a
function of the other two letters, and another product separating the
last letter instead. Bounding each term against the target is dangerous.
The two terms can be large and nearly cancel. In higher dimension there
can be exponentially many possible cuts. Our question is about the
angle of the final sum, including all its entries off the code.
The example illustrates the normalization. Our bounds require much
larger parameters.

\subsection{Model and statements}
All array spaces are complex Hilbert spaces, with Frobenius norm denoted
by $\|\cdot\|$ and inner product conjugate-linear in its first argument.
For nonzero arrays put
\[
 \ov(V,X)=\frac{\sum_y |V(y)X(y)|}{\|V\|\,\|X\|}.
\]
It dominates the absolute cosine, even after independent phase changes
at every entry. A \emph{full code} of length $2r$ on an alphabet of
size $q$ projects bijectively to every $r$ positions. A \emph{partial
code} only requires injectivity. An example of a full code evaluates
all polynomials of degree below $r$ at $2r$ distinct elements of
$\F_q$. Uniqueness and existence follow by interpolation. The alphabet
field is used to specify the support. All circuit computations below
are over $\C$.

For a set of rows $J$, a circuit computes a polynomial in the variables
$x_{ia}$ with $i\in J$ and $a$ a letter. Extract the coefficient of
$\prod_{i\in J} x_{i,y_i}$ for each $y$. Call the resulting array a
\emph{circuit array}. We count binary multiplication gates and allow
free affine combinations and arbitrary reuse of earlier values.
There is no degree restriction on intermediate polynomials. Write
$\A_A(J,L)$ for sums of at most $L$ circuit arrays of individual cost
at most $q^A$. All real upper bounds on counts are rounded down.
A \emph{cut product} is $f(y_S)g(y_{J\setminus S})$ for a nonempty proper
subset $S$ of $J$, with no cost restriction on $f,g$. Write $\B(J,K)$
for sums of at most $K$ such products in total. Overlines mean Euclidean
closure of the indicated \emph{whole} set of sums.

Unless a statement specifies otherwise, take
\[
     h\in\mathbb N,\quad q=2^{2h},\quad w=\log_2 q,\quad
     r=\lfloor\sqrt h\rfloor,\quad d=2r,\quad M=q^r.
\]
Let $T=\ind_C$ for a full code $C$. Split the rows into $I,J$ of sizes
$j=r-t$ and $m=r+t$. Define $B$ with entries $B_{y,l}=T(l,y)$,
$y$ on $J$, $l$ on $I$. If $j\le r$, each column contains $q^t$
ones on disjoint supports. Hence $B^*B=q^t\mathrm{Id}$. For unit
vectors $u_i$ on the omitted rows put
\[
 V=q^{-t/2}B\bigotimes_{i\in I}u_i .
\]
An empty product is one. The norm of $V$ is one. Any nonzero
weight vectors can be normalized separately without changing the
overlap. A zero vector would make the overlap undefined.

\begin{theorem}[Product weights]\label{th:main}
For every fixed $A\ge1$ there are $c>0$, $t_0\ge2$ and $h_0$, depending
only on $A$, such that for $h\ge h_0$ and $t_0\le t\le r$ the following
hold for every full code, every choice of rows and weights and every
nonzero $X$ in the indicated class.
\begin{align}
 X\in\overline{\A_A(J,q^{ct})}
 &\quad\Longrightarrow\quad \ov(V,X)\le q^{-ct},\label{eq:ar}\\
 X\in\overline{\A_A(J,q^{ct})+\B(J,q^c)}
 &\quad\Longrightarrow\quad \ov(V,X)\le q^{-c/\sqrt{\ln(2t)}}.\label{eq:mix}
\end{align}
\end{theorem}
One may decrease $c$ in both inequalities while keeping $t_0,h_0$
fixed. The threshold on $t$ matters. Pin each omitted row to a single
letter. For any fixed integer $0\le t<A$ there are only $q^t$
surviving words. Listing their monomials uses at most
$(m-1)q^t\le q^A$ products for large $h$, achieving overlap one.
For any sufficiently large fixed $t$ the estimates apply
with just $t$ rows beyond half the original length.

In \eqref{eq:mix} the total
allowance includes a separate matrix of rank at most $q^{c/2}$ at every
cut for large $h$, since $2^m=q^{o(1)}$. If no row is omitted we obtain
a different, larger per-cut budget.

\begin{theorem}[One budget per cut]\label{th:cuts}
For fixed $A\ge1$ there is $c>0$ such that, for large $h$, one may add to
$\A_A([d],q^{cd})$ one matrix of rank at most $q^{c\sqrt{a}}$ for
\emph{each} nonempty proper $S\subset[d]$, where
$a=\min(|S|,d-|S|)$ and the matrix groups $S$ against $S^c$.
Every nonzero $X$ in the closure of this sum satisfies
$\ov(T,X)^2\le q^{-c/\sqrt{\ln d}}$. Both orientations are counted.
\end{theorem}

\subsection{One larger circuit alongside the smaller ones}
The separate limit on each circuit in Theorem~\ref{th:main} matters.
A single circuit can reuse products across its entire computation.
Splitting its gates into short lists need not split its output into
a sum of cheap arrays. We now allow one larger circuit \emph{in
addition} to the original list, with a possibly smaller constant $c$.

Set $D=2t$. Choose any $K\subseteq J$ of $D$ positions. These are
the rows that will remain in the comparison after a second, auxiliary
contraction. Call them moving rows. The other $j$ rows of $J$ are
stationary. For an oriented cut $S\mid J\setminus S$ put
\[
 a=|S\cap K|,\qquad
 g_D(a)=\max\left\{1,\sqrt{a(D-a)/D}\right\}.
\]
Thus every cut has an allowance, even if it puts all of $K$ on one
side. When $a=t$, the second term is $\sqrt{2t}/2$.

\begin{theorem}[Simultaneous budgets]\label{th:large}
Fix $A\ge1$ and $0<\eps<1/2$. There are $c>0$, $t_0\ge2$ and $h_0$
depending only on $A,\eps$ such that for $h\ge h_0$ and
$t_0\le t\le r$ the following holds for every full code, choice of
omitted rows, unit product weights and set $K$ as above. The sum
may include all three kinds of arrays below.
\begin{enumerate}
\item at most $q^{ct}$ circuit arrays with at most $q^A$ products each,
\item one further circuit array with at most
      $q^{(1/2-\eps)\sqrt{2t}}$ products,
\item for each nonempty proper $S\subset J$, one matrix across the
      indicated cut of rank at most $q^{(1-\eps)g_D(|S\cap K|)}$.
\end{enumerate}
Every nonzero $X$ in the Euclidean closure of these sums satisfies
\begin{equation}\label{eq:large}
                   \ov(V,X)\le q^{-c/\sqrt{\ln(2t)}}.
\end{equation}
\end{theorem}
The second allowance can cover several circuits if their combined
product count fits, since addition is free. Both orientations of a
cut count. In particular we may take rank $q^{1-\eps}$ everywhere
without choosing preferred rows. At rank $q$ a single one-row cut
would already allow every array.

\field{How much of the exponent survives?}
With all positions retained, $2t=d$, so the exponent on the additional
circuit approaches $\sqrt d/2$ in leading constant. If $r$ is even and we sum out
half of the $r$ omittable positions, $2t=r$ and the exponent loses
a factor of $\sqrt2$. For fixed $t$ one cannot keep an exponent that
grows as $\sqrt d$ uniformly over all weights. The pinned example
above costs at most $(m-1)q^t$ and has rank at most $q^t$ on every
cut. It also rules out basing the growing cut allowance just on the
size of a balanced cut of $J$ when $t$ stays fixed. We make no
optimality claim for the dependence on $t$.

\field{Where the difficulty lies}
Exact and border circuit bounds are known for evaluation codes
\cite{zr}, and there are quantitative correlation bounds for other
tensor resources \cite{wang,zrl}. For cut products alone, a theorem
of Barez \cite{barez} gives a stronger bound in the range of
\eqref{eq:mix}, as we show in Section~\ref{sec:marginals}. Adding
circuits changes the question. A bound on each of two sums separately
would be relative to its own norm, which could be arbitrarily large
compared with the norm of their sum.
The test here must survive arbitrary
product weights and entries outside the support. Its quantitative
conclusion applies even if some summands diverge along a sequence
converging to $X$. Section~\ref{sec:status} compares the models.

\field{Proof route}
First we encode letters by groups of shares. We derive a signed
comparison for full supports, then pass to partial supports on powers
of the alphabet. A common choice of share positions makes every small
circuit, the larger circuit and every allowed cut inexpensive.
The crucial order of operations is to add the small circuits at a
fixed set of sites for each tree shape and row assignment, then
encode their letters. This keeps the cost of
choosing a circuit independent of the width needed to handle the
large circuit. We then contract the $j$ stationary rows of $J$ to
reduce the test to $2t$ rows.
A random mask suffices for \eqref{eq:ar}. For \eqref{eq:mix} and \eqref{eq:large} we must
also remove products that would lose a whole side under contraction.
We project away their last surviving vectors. The key is to count
how many codewords can still match a prescribed tuple after each
mask. Before the last step this count controls what the projections
can remove. At the end it lets us split all the survivors into
partial codes. This argument and an alternative finite estimate
are due to \texttt{@blueberryvertigo} \cite{prefixcomment}.
The later sections apply Theorem~\ref{th:main} to derivatives
and to a compression that could in principle erase a large error.

\field{Limits of the conclusions}
These bounds are about coefficients and ordinary mixed derivatives.
They give no lower bound for factor-two approximation of scalar values.
The threshold $t_0$ depends on the circuit exponent. We do not obtain
a decision lower bound or a separation of complexity classes.

\section{A comparison for signed supports}\label{sec:comparison}
We first fix $t\ge1$, an alphabet of size $q\ge2$ and the dimension
of the placement. A position is a point in
a Euclidean space, and all indices at one position are grouped. Use
$\mathcal G(u)=\sqrt{2\pi}\,\E u(g)$ for a standard Gaussian direction
$g$ and $W(S)=\mathcal G(\max_{s\in S}g\cdot s)$ for finite nonempty $S$.
A letter of an abelian group of order $q$ carries $w=\log_2 q$ bits.

\subsection{External geometric results used}
Here are the inputs from \cite{atg}, stated to specify exactly where we
use that preprint. Write $\prc$ for the supremum of log-base-two values
over ordinary spectral systems on the whole ambient flat over $\C$.
The ambient dimension stays fixed in every box limit.
\begin{enumerate}
\item In a system, local linear operations cannot increase value.
Tensor products add values. A nonzero local vector has value zero.
A label of dimension $b$ shared at $S$ costs $W(S)\log_2 b$.
In particular a two-site wire costs length times bits.
A sum of $b$ tensors can use a common branch label at cost
$W(S)\log_2 b$ above the largest summand value, by direct sum and
local maps. These upper rules hold for $\prc$ by taking a supremum.
See Sections 3--4 of \cite{atg}.
\item For an abelian subgroup indicator at positions $z_i$, the
Gaussian cut formula of Appendix A gives, in each such system,
\[
 \frac12\mathcal G\left(\int_{\R}\log_2\operatorname{rank}
     T_{\{i:g\cdot z_i>s\}\mid\{i:g\cdot z_i\le s\}}\,ds\right).
\]
The two sides of the subscript index a matrix. Translates are allowed.
\item A uniform bound holds at every nonexpansive image of the positions
in a complete ordinary spectral space. Uniform bounds add under network
contraction and scale with the placement. To turn $\prc(X)\le a$
into a uniform bound, for each $\delta>0$ one may append a fixed
product of binary wires of total length $\lambda$ and obtain the bound
$a+\delta+\lambda$. Additional points used in the test may be included
in the network. The same wires can serve finitely many alternatives by
taking their union with multiplicity. See the opening of Section 7 and
the wire test in Section 8 of \cite{atg}.
\item Use the boundary flux lemma of Section 7 with its high-precision
alternative. On a fixed finite set of points, take signed $0,\pm1$
tensors with $O(N)$ total bits of format. For every chamber of a fixed
finite central hyperplane arrangement, suppose designated incoming
indices parametrize the support bijectively by their full product.
If the entrywise error is $2^{-\omega(N)}$, a uniform bound on the
approximant is at least
\[
  \mathcal G\Big(\sum_{\text{incoming }i}
             (g\cdot z_i)\log_2 b_i\Big)-o(N)
\]
for leg dimensions $b_i$. Gaussian normalization follows by polar
coordinates. The required modular flat exists by the Euclidean flats
theorem of Section 5, proved by the dimension induction in \cite{atg}.
\end{enumerate}
These inputs concern different objects. In particular the subgroup
price formula will only be applied to subgroups. The incoming indices
in the last input allow us to handle signs and nonlinear codes.

\subsection{From ordered letters to a price}
For the ordered entropy and share calculations we follow the approach
of Zhu and Ren \cite[Theorem 5.1 and Sections 6.1--6.3]{zr}.
For a subgroup $D$ write $h(S)=\log_2|\pi_S D|$. Its nonzero matrix
rows across $S$ are indicators of equal or disjoint cosets of the
subgroup on the other side with zero $S$ coordinates. Hence the rank
is $|\pi_S D||\pi_{S^c}D|/|D|$, over any field. In the order of
decreasing projections $u_i=g\cdot z_i$, let $\Delta_i$ be the
increment of $h$ on adjoining $i$ to its predecessors. The integral
of log rank is the sum of $\sum_i u_i\Delta_i$ and its analogue for
$-u$. Indeed, expand $h(S)+h(S^c)-h(\text{all})$ as two sums of
increments and integrate the steps relative to a step at zero.
Ties telescope within each equal-height group. By symmetry the price
is $\mathcal G(\sum_i u_i\Delta_i)$.

Encode each of $2t$ letters by a finite formula of maxima and minima
of linear forms in $g$. Use a separate leaf for each occurrence at
the coefficient vector of that form. At a maximum copy the letter to
both children. At a minimum choose two letters summing to the parent
in all possible ways. The linear map $U$ takes a basis word to the
indicator of the resulting leaf assignments. All these fibers are
disjoint and equally large. Indeed complete shares reconstruct every input, and
the number of free split choices is independent of it. Consequently
$U^*U$ is a positive scalar multiple of the identity. Thus $U$ preserves cosines. The relation
including an input leg is a subgroup.

For uniform independent choices at the splits, a partially exposed
subtree either determines its parent or has observations independent
of that parent. At a copy, either child suffices. At a split, both
child letters are needed, since one unobserved summand with independent
observations makes the other uniform. More precisely, conditional on
a parent, multiply the two conditional support counts at a copy.
At a split multiply them and include one extra factor $q$ if at least
one child is determined by its own observations. If both are determined
their letters must sum correctly. If neither is determined the child
supports are independent of their letters. This induction also gives
uniform probabilities on feasible observations. On exposing one more
leaf every conditional log count therefore gains zero or $w$ bits
(the gain cannot exceed one letter). At the first determination of the
parent its conditional gain is zero, since with unknown uniform parent
there is an additional gain of one letter.

Write $h_i(g)$ for the value of the formula. This is the projection
where the parent is first determined in decreasing order. Let $w\beta_i$
be $\mathcal G$ applied to the sum of projected conditional increments
given the parent. Including the input at $z$ adds
$w\mathcal G(\max(h_i,g\cdot z))$. Assume exactly $t$ of the $2t$
heights are positive almost surely. Put
\[
 B_0=\sum_i\big(\beta_i+\mathcal G(\max(h_i,0))\big),\qquad
 s_i(z)=\mathcal G\big(\max(h_i,0)-\max(h_i,g\cdot z)\big).
\]
Thus supplying arbitrary inputs at the origin costs at most $wB_0$,
and using $z_i$ saves $w\sum_i s_i(z_i)$ before charging the supply.

For any prefix of the exposed leaves let $F_i$ count the feasible
observations at row $i$ conditional on its input. Let $u$ count the
rows whose own observations reveal their input. The number of feasible
prefixes for an encoded full code is
\[
                        q^{\min(u,t)}\prod_i F_i .
\]
Indeed the revealed inputs have $q^{\min(u,t)}$ possible joint values,
each with $q^{\max(t-u,0)}$ extensions to words. Observations in the
remaining rows have the same support for every input. Hence every
feasible prefix has the same number of completions. Beyond the
conditional increments, a full letter is added at each of the first
$t$ determinations. The encoded full code, even a nonlinear one, has
the same free indices in every order as the additive reference. A free index ranges over its whole alphabet
for every feasible prefix. A determined index has one possible value.
The integrated sum of the free bits times their projections is $wB_0$.

\begin{proposition}[Signed comparison]\label{prop:sign}
Let $U$ be the encoding above on $2t$ moving letters, with exactly
$t$ positive heights almost surely. Assume its alphabet group admits
an additive full reference code. Let $Y_0$ take values in $\{-1,1\}$
on any full code and vanish elsewhere. For nonzero $X$, put
\[
 f=\frac{|\ip{Y_0}X|^2}{\|Y_0\|^2\|X\|^2}.
\]
If $f>0$ and the leaf sites $S$ have $W=W(S)>0$, then
\[
                wB_0-\prc(UX)\le W\log_2(1/f).
\]
One may include the origin in $S$. At width zero all sites coincide,
so the integrated free sum and the price are both zero.
\end{proposition}

\begin{proof}
Put $a=\prc(UX)$ and suppose $b=2^{(a-wB_0)/W}<f$. Fix an integer
$k$ with $b^k<f^k/4$. Form $Y=(UY_0)^{\otimes k}$ and $X_k=(UX)^{\otimes k}$.
Decompose the ideal tile orthogonally as
\[
              Z=\frac{\ip{X_k}Y}{\|X_k\|^2}X_k,\qquad J'=Y-Z .
\]
Their relative squared masses are $p=f^k$ and $1-p$. The projection
costs at most $ka$ by the product rule and scalar invariance. The
remainder costs at most $kwB_0$ by origin supply, since it is in
the image of $U^{\otimes k}$.
Omit zero summands. In particular the argument includes $p=1$.
Set
\[
       \rho=\sqrt{p b^k}+\sqrt{1-p}<1
\]
using $\sqrt{1-p}\le1-p/2$. Choose $2\delta<-W\log_2\rho$.
Append to every tile the same probes testing the two alternatives
with slack $\delta$, and separate probes for one binary label shared
on $S$ with slack $\delta$. Write $\lambda$ for their combined length.
The ideal augmented tile has integrated free sum $kwB_0+\lambda$.

\field{The network}
Give every leaf in every copy and every probe end its own slot,
including coincident ones. Let $K$ be their number, $z_i$ their positions,
$e_i$ the abstract coordinate steps and $L e_i=z_i$.
The additive reference for the tile includes identical probe wires.
A check is the indicator of its annihilator in the product of character
groups. Identify each dual alphabet with a set of the same size.
In reverse order the check makes exactly the complementary free
decisions. Indeed for any suffix $A$ the size of its check projection is
\[
       \Big(\prod_{i\in A} b_i\Big)\frac{|\pi_{A^c}D|}{|D|}
\]
for reference $D$ and slot sizes $b_i$, by counting characters trivial
on the subgroup supported in $A$. This follows also by dividing the
annihilator size by its kernel on projection. The ratio for one slot
is $b_i$ divided by the forward ratio. All subgroups have uniform
projection fibers.

Take a tile at each $u\in\{0,\ldots,R-1\}^K$ with port $i$ at
$L(u+e_i)/R$. At every $v$ in the union of the translated boxes
put a local check at $Lv/R$. Join slot $i$ to tile $v-e_i$ when
present. Leave all other ports external. Use $T'=R^3$ independent
replicas, $n=T'R^K$ tiles and $N=n/R$. Only $O(N)$ bits are external,
since missing neighbors occur in a fixed number of boundary layers.

Order steps by decreasing projection, breaking ties by one secondary
linear form on the abstract lattice with distinct step values. Sweep
tiles by decreasing projected centers with the same secondary order.
For every free tile port $i$, the check determines its value from
check-free slots $l$ later in step order. Their source tiles
$u+e_i-e_l$, when present, are earlier in the sweep. Thus every
assignment of external check-free symbols extends uniquely. At the end
complete the checks in reverse slot order. Independent permutations
and signs at every port preserve this argument, interpreting each
symbol in the local basis. Each boundary entry on the support is
therefore $\pm1$. Its squared norm is the number of incoming assignments,
say $2^{A'}$ with $A'=O(N)$ independent of the permutations.

To compute the flux, sum the projected bits of all check-free slots
and subtract their internal occurrences. Check center contributions
integrate to zero because the total number of free bits of a check
is independent of order. Internal check-free slots are exactly the
nonfree tile slots. Their tile centers likewise integrate to zero.
The negative sum over their offsets equals the sum over free offsets
after integration since the sum over all offsets has mean zero.
This yields $N(kwB_0+\lambda)$. The chambers depend only on the fixed
slot differences, with permanent ties resolved as above.

\field{Select patterns before charging for the sum}
Expand all tiles as $Z+J'$, leaving probes fixed. For a particular
pattern with $l$ copies of $Z$ write
\[
        P=p^l(1-p)^{n-l},\qquad D'=(b^k)^l .
\]
Keep the patterns with $D'\le P$. Over all patterns
$\sum\sqrt{PD'}=\rho^n$, so the discarded $P$ mass and the retained
$D'$ mass are each at most $\rho^n$.

At each port choose a uniform permutation and independent unbiased
signs for its letters, independently across ports, using the same
choices for all patterns. The expected boundary inner product of two
networks is the product of their vertex inner products divided by the
product of internal dimensions. In the double expansion a disagreement
at a port averages to zero by the signs. For equal indices, averaging
permutations gives a local inner product divided by all local dimensions.
Summing common edge and external indices cancels all but one factor
per internal edge. The same cancellation is obtained by uniform translations instead of
permutations when the alphabet is a group. Thus patterns are orthogonal in expectation and
each diagonal mean is $2^{A'}P$, by comparison with the ideal network.
Some choice has squared error at most $2^{A'}\rho^n$. This implies
entrywise error $2^{-\omega(N)}$ since $n=RN$.

Group patterns by the count $l_u$ of $Z$ among the $T'$ copies at each
position. Keep whole groups. For one group of total count $l$ the
multiplicity $H=\prod_u\binom{T'}{l_u}$ satisfies $H(b^k)^l\le\rho^n$.
At each position sum over local choices before the checks. The sum
uses a label of dimension $\binom{T'}{l_u}$ on the original leaf sites.
For any nonexpansive image, each branch has the tested cost for its
$Z,J'$ tiles with their probes. The probe product is common and can
be factored out before summing. The selector uses at most $T'$ bits.
Multiply the one-bit tested inequality by its log dimension and bound
the unused probe fraction directly by wire length. Explicitly, with
$h_u=\log_2\binom{T'}{l_u}$ and selector probes $W'$ of length
$\lambda'$, the label charge plus its probes in that image is
\[
 h_u H_{\rm im}(\text{binary label})+T'H_{\rm im}(W')
 \le h_u(W+\delta)+T'\lambda',
\]
where $H_{\rm im}$ here denotes the log value in the image. This follows by
splitting $T'$ into $h_u$ and $T'-h_u$. Equivalently round
up to a whole bit at a cost of at most $W+\delta$ per position.
The fixed permutations and signs are local maps after this sum.
Adding position costs and scaling by $1/R$ gives a uniform bound
\[
 \begin{aligned}
 &N(kwB_0+\lambda+2\delta)
     +\frac{W}{R}\log_2\big(H(b^k)^l\big)+o(N)\\
 &\hspace{12mm}\le N(kwB_0+\lambda+2\delta+W\log_2\rho)+o(N).
 \end{aligned}
\]
Local checks add no cost. The rounding contribution is $O(R^{K-1})$.

\field{Return to fixed terminals}
All boundary locations are bounded independently of $R$. Move them
to a fixed mesh of radius $\xi$ by wires. This changes both the uniform
bound and the ideal flux by at most $O(\xi N)$, retaining the same
incoming lists. There are at most $(T'+1)^{R^K}$ groups. At the mesh
one can sum them with a common label distributed from one mesh point
by wires for $O_\xi(R^K\log(T'+1))=o(N)$ bits times distance.
Choose $\xi$ small compared with the strict per-$N$ gap, then let
$R$ grow. The resulting bound contradicts boundary flux. All dimensions,
probe lists and sector choices were fixed before this limit.
\end{proof}

\field{Why the sign count matters}
For two binary rows and the diagonal code, use a single leaf per row
at $1$ and $2$ on the real line. Take $X=Y_0$ with all signs positive.
The two heights $g,2g$ are simultaneously positive or simultaneously
negative. The origin supply costs $1+2=3$, but the diagonal is one
binary wire of length one and $f=1$. The proposition would fail if
the sign count were dropped. In Section~\ref{sec:prices} each of two
branches has precisely half of its heights positive.

\section{Partial codes and one stationary label}\label{sec:partial}
A subset of the moving words will often be left after a contraction.
It would suffice to complete this partial code with small padding.
We give another argument that loses a constant fraction of weight
once, even on arbitrarily high powers. It uses switching as in the
embedding literature \cite{potapov}.

\begin{lemma}[Weighted switching]\label{lem:switch}
Let $D$ be an additive full code on $2t$ rows over a fixed finite
abelian group $A$. For every $n\ge1$ give arbitrary nonnegative
weights to a partial code on the alphabet $A^n$. Some full code on
that same alphabet contains at least a $1/L$ fraction of the weight,
where $L$ depends only on $A,t$.
\end{lemma}
\begin{proof}
Regard a word as $n$ columns and put $D_n=D^n$. Fix a half of the rows.
Let $\delta(x)$ be $x$ minus the word of $D_n$ matching that half.
Two columns have equal defects exactly when their difference belongs
to $D$. Let $R_x$ consist of words $z\in D_n$ for which each column
of $x-z$ is a function of the corresponding defect column, using one
function for all columns. It contains $x-\delta(x)$.
Replace $R_x$ by $R_x+\delta(x)$. On any given half this acts on
projections like adding the unique word of $D_n$ with the prescribed
half of $\delta(x)$. That word is itself a function of the defect
column by column. Adding it permutes $R_x$ by the defining equality
condition, so the set of projections onto the half is unchanged.
Disjoint regions can therefore be replaced at once, giving a full
code containing the requested words.

Here is the quantitative disjointness argument. Set
$T_0=|(A^{2t})^{A^{2t}}|$. A word $z\in R_x$ can be specified from
$x$ by one of $T_0$ functions. Also $R_{x+u}=R_x+u$ for $u\in D_n$.
Permute each row alphabet $A^n$ independently and uniformly by $\pi$.
Fix \emph{both} distinct requests $x,y$ with exact agreement set $S$.
Let $V_S$ be the words of $D_n$ vanishing on $S$. We show
\[
  \Pr(R_{\pi x}\cap R_{\pi y}\ne\varnothing)\,|V_S|
                \le 2^{2t}T_0^2 .
\]
For a colliding permutation and any $u\in V_S$, select a common $z$.
Record a name for $z$ relative to $\pi x$ and for $z+u$ relative to
$\pi y+u$. In each row transpose the image of the $y$ letter with its
translate by $u_i$, except when the translate equals the image of the
$x$ letter. Record the changed permutations and one exception bit per
row. The new image of $x$ is unchanged since $u$ vanishes on agreements.
The translated image of $y$ is read from the new $y$ image, or from
the $x$ image on exceptions. Decode the two names and subtract to
recover $u$. This undoes each transposition and recovers $\pi$.
Counting these records proves the inequality.

For fixed $x$, fewer than $t$ rows can agree with a competitor. For
each $S$, extending the difference on a fixed half containing $S$
injects these competitors into $V_S$. Summing the probability bound
over competitors and then agreement sets gives expected degree at
most $K_0=2^{4t}T_0^2$ in the graph of intersecting regions.
Choose a permutation with weighted total degree at most $K_0$ times
total weight. Delete degrees above $2K_0+1$, losing at most half the
weight. Repeatedly keep a heaviest remaining vertex and delete its
neighbors along with it. The selected independent set retains a fraction
at least $1/[2(2K_0+2)]$. Switch and undo the permutations.
\end{proof}

Continue with the encoding of Proposition~\ref{prop:sign}. Assume the
sign count there, an additive full reference on its alphabet group,
and $W>0$. For a partial code $D'$ and nonzero $X$ on moving rows, the lemma
and Proposition~\ref{prop:sign} give
\begin{equation}\label{eq:partial}
 q^{-t/2}\sum_{a\in D'}|X(a)|
       \le 2^{-(wB_0-\prc(UX))/(2W)}\,\|X\|.
\end{equation}
Indeed, use the weights $|X^{\otimes n}|$ on $(D')^n$. On the whole
selected full code choose real signs aligning either real or imaginary
parts, whichever has the larger absolute sum. This retains at least
half the selected sum, including any extra positions. The grouped
alphabet has the reference $D^n$, encoding is the product encoding,
and the origin cost is $nwB_0$. The power costs at most $n\prc(UX)$.
After taking $n$th roots the factor $2L$ disappears. In particular
the constants need not be uniform as $t$ or $q$ grow later.

\begin{proposition}[A stationary label]\label{prop:stationary}
With the same encoding, sign count and additive reference, append one
finite label $b$ at the origin and use the width $W>0$ including the
origin. Let $X$ be nonzero and $V$ be unit, with the
support at each fixed $b$ a partial code on the $2t$ moving positions.
Suppose the marginal of $|V|^2$ on any $t$ moving positions is uniform.
Then
\[
 \ov(V,X)^2\le 2^{-(wB_0-\prc(UX))/W}
\]
where $U$ leaves the stationary label unchanged.
\end{proposition}
\begin{proof}
Normalize $X$, put $F=\ov(V,X)>0$, and take $n$ copies.
Group the support of $V^{\otimes n}$ by the multiplicities of its
original entries. There are at most $D_n'=(n+1)^{|\supp V|}$ types.
Some type $E$ has constant squared weight $p>0$ with
$\sqrt p\sum_E |X^{\otimes n}|\ge F^n/D_n'$.
At most $1/(p q^{tn})$ members extend each half assignment.
Hence a given member has at most $H/(p q^{tn})$ competitors agreeing
on some half, $H=\binom{2t}t$. All competitors have different labels
from that member.

Keep each grouped label independently with probability
$\theta=p q^{tn}/(2H)$. A member survives with its label and without
any competitor with probability at least $\theta/2$ by a union bound.
These isolated members give a partial code $E'$ on the moving rows.
Contract the entire label of $X^{\otimes n}$ against independent signs
on the kept labels, zero elsewhere, giving $Y$. Then $\E\|Y\|^2=\theta$.
Conditional on keeping a label, pairing with its sign shows that the
expected magnitude at its moving tuple is at least the magnitude of
that summand. Consequently some nonzero realization satisfies
\[
  \frac{\sum_{E'}|Y|}{\|Y\|}
    \ge\frac{\sqrt\theta}{2}\sum_E|X^{\otimes n}|
    \ge \frac{q^{tn/2}F^n}{2\sqrt{2H}\,D_n'} .
\]
Use Lemma~\ref{lem:switch} at this $n$, with the \emph{original}
alphabet, and sign as above. The contraction is local and costs at
most $n\prc(UX)$. Apply Proposition~\ref{prop:sign} and take roots.
\end{proof}

\field{When a reference exists only after grouping}
For any nontrivial finite abelian alphabet group $A$, a fixed power
$A^b$ admits an additive full reference. Indeed decompose $A$ into
cyclic prime-power factors. Take one $b$ with $p^b\ge 2t$ for each
prime involved. For each factor $\mathbb Z/p^e\mathbb Z$, evaluate
polynomials of degree below $t$ at $2t$ distinct points of $\F_{p^b}$.
In an $\F_p$-basis this is a $2tb$ by $tb$ matrix over $\F_p$.
Lift the entries of this one matrix to $\mathbb Z/p^e\mathbb Z$.
Every choice of $t$ output blocks has determinant nonzero modulo $p$
by interpolation, hence a unit in the lifted ring. The lifted image
is therefore the required code on $(\mathbb Z/p^e\mathbb Z)^b$.
Take the direct product over the factors.

This removes the reference assumption from Proposition~\ref{prop:sign},
\eqref{eq:partial} and Proposition~\ref{prop:stationary} by applying
each statement to $b$ copies first. Group the stationary labels too.
Every full or partial projection property persists, and uniform
marginals multiply. The copy and sum rules act coordinatewise, hence
the grouped map is $U^{\otimes b}$ up to local permutations.
The conditional increments in letters, $B_0$ and $W$ stay fixed,
$w$ becomes $bw$, and squared cosines and absolute overlaps take
their $b$th powers. Since
$\prc((UX)^{\otimes b})\le b\prc(UX)$, division by $b$ in the
logarithmic bounds gives the original conclusions. This grouping
is fixed before the limit in the switching argument and makes no
claim about completing every partial code on the original alphabet.

\field{Applying the stationary estimate}
For a full code on $2r$ rows, $q^{-t/2}Bu$ with \emph{any joint} unit
$u$ on $I$ satisfies the proposition when $J$ is partitioned into
$2t$ moving rows and $j$ stationary rows. A half and the stationary
tuple determine the word. At a fixed half, the omitted tuple runs once
over all possibilities. Joint contraction of the stationary label is
free at a single geometric position. Implementing it by a small
arithmetic circuit is a separate issue.

\section{One encoding for circuits and all cuts}\label{sec:prices}
Write $D=2t$, with $t\le r$. In this section we work on $D$ rows,
before introducing the extra stationary rows. We prove two estimates
for any partial code $E$. Even if $E$ has very few words we divide
by $q^{t/2}$, the norm of the \emph{full} code indicator.

\begin{proposition}[Comparison on the moving rows]\label{prop:move}
Fix $A\ge1$ and $0<\eps<1/2$. For some $p_0>0$ and all sufficiently
large $t,h$ with $t\le r$,
\begin{equation}\label{eq:moving}
 q^{-t/2}\sum_{y\in E}|X(y)|
 \le\|X\|\begin{cases}
 q^{-p_0t} &\text{for the small circuits alone},\\
 q^{-p_0/\sqrt{\ln D}} &\text{for the simultaneous sum}.
 \end{cases}
\end{equation}
Both cases allow $q^{p_0t}$ circuits of $q^A$ products each.
The simultaneous sum also allows one circuit of
$q^{(1/2-\eps)\sqrt D}$ products and, on each nonempty proper
oriented cut with sides $a,D-a$, a matrix of rank at most
$q^{(1-\eps)g_D(a)}$. Both estimates extend to the closure of the
corresponding sums.
\end{proposition}

The proof occupies the rest of the section. We measure savings
relative to the origin cost $wB_0$ of Section~\ref{sec:comparison},
in units of $w=\log_2 q$. A saving of $u$ means an upper bound
$w(B_0-u)$ on $\prc(UX)$. By \eqref{eq:partial} this gives a factor
$q^{-u/(2W)}$ at output width $W$. Two small costs must be kept
separate. Selecting a circuit from a long list is cheap if the
selection is made at sites of bounded width. Selecting one of the
possible ways to expand a circuit into a tree can use more widely
separated sites, since there are relatively few trees.

\subsection{Heights and their first-order savings}
Use $m_0$ colors, with $m_0$ an even constant to be fixed below.
Give $m_0\lfloor D/m_0\rfloor$ rows equally many of each color.
The remaining rows come in pairs. Use independent standard Gaussian
coordinates $C_1,\ldots,C_{m_0}$ for colors and $P_1,\ldots,P_D$
for individual positions. Write
\[
 H_i=C_l-\operatorname{med}_{v\ne l} C_v
 \quad\text{on a row of color }l,\qquad
 K_i=P_i-\operatorname{med}_{v\ne i}P_v.
\]
Use $C_1,-C_1$ on each leftover pair for $H$. Each list has
exactly $D/2$ positive entries almost surely. For example, $K_i>0$
precisely when $P_i$ is in the top half. Both medians of differences
are finite max-min formulas by order statistics.

For the small circuits alone use height $H_i$. For the simultaneous
comparison choose $s$ so that $\rho=2^{-s}\le\eps/8$ and let $a_0$
be the maximum of $s$ further independent standard normals. Use
\begin{equation}\label{eq:combined}
 h_i=\max\{\min(K_i,a_0),\,\min(H_i,-a_0),\,\min(a_0,-a_0)\}.
\end{equation}
This clips $K_i$ to $[-|a_0|,|a_0|]$ when $a_0>0$ and clips $H_i$
there otherwise. Thus the same branch is selected for every row and
the required sign count is preserved. The color branch has probability
$\rho$. In the first construction the output width is bounded by a
constant. In the second it is $O_{s,m_0}(\sqrt{\ln D})$, since all
leaves are signed coordinates or differences of two coordinates and
$\E\max_i|P_i|\le\sqrt{2\ln(2D)}$ by the exponential moment bound.
Include the origin in both widths.

Let $\mu_n=n^{-1}\sum_{l=1}^n e_l$ in a block of $n$ coordinates.
There is a constant $C\ge1$ depending only on $s$ such that, for
$\|z\|\le1/2$, the savings $s_i(z)$ defined in Section~\ref{sec:comparison}
satisfy
\begin{align}
 s_i(z)&\ge \alpha_C(e_l-\mu_{m_0})\cdot z-C\|z\|^2
       &&\text{for color }l,\ z\text{ in color coordinates},\label{eq:color}\\
 s_i(z)&\ge \alpha_P(e_i-\mu_D)\cdot z-C\|z\|^2
       &&\text{for }z\text{ in private coordinates}.\label{eq:private}
\end{align}
In the first construction only \eqref{eq:color} is needed. For
large enough $m_0,D$, $\alpha_C\ge\rho/2$ in both constructions and
$\alpha_P\ge1-\eps/4$ in the second.

Here are details of the median estimate, following
\cite[Lemma 6.3]{zr}. For $u=g\cdot z$ the linear contribution
to $s_i(z)$ is $\mathcal G(u\ind_{h_i>0})$, since $\E u=0$.
In a block $G$ of even size $n$ with active median height
$G_l-M_l$, $M_l=\operatorname{med}_{v\ne l}G_v$, its coefficient
vector is $a_n(e_l-\mu_n)$. Indeed the other coordinates have equal
coefficients and the sample mean is independent of the order.
Summing the diagonal coefficients gives
\[
 a_n=\mathcal G\Big(\sum_{\rm top\ half}G_v\Big)/(n-1)\longrightarrow1.
\]
The top half differs from the positive list in
$|\#\{v:G_v>0\}-n/2|$ observations. The expected sum of the
absolute values in the difference is $O(n^{3/4})$ by Cauchy,
the binomial variance and $\E\sum G_v^2=n$. The positive list has
$\mathcal G$-sum $n$. An inactive independent block contributes
zero to the linear term. Thus $\alpha_C$ is $a_{m_0}$ or
$\rho a_{m_0}$, and $\alpha_P=(1-\rho)a_D$.

To bound the loss from the linear term, a switch of the maximum
requires $|h_i|\le |u|$ and costs at most $|u|$. First ignore clipping.
In the active block write $u=z_l G_l+R$ and condition on all coordinates
other than $G_l$. With $v=G_l-M_l$, the switch condition implies
$|v|\le 2|R+z_l M_l|$, and there $|u|\le2|R+z_lM_l|$.
The conditional density of $v$ is bounded, so the expected loss is
$O(\E R^2+z_l^2\E M_l^2)=O(\|z\|^2)$. Uniformly in $n$,
$\E M_l^2\le2$, since at least half the observations have magnitude
at least $|M_l|$. If $u$ is independent of the selected height,
the same loss bound follows from its bounded density, conditioning on
the median when needed. Finally clipping can introduce a switch
only on $|a_0|\le |u|$. The bounded density of $a_0$ and its
independence from $u$ give $O_s(\E u^2)$ further loss, as claimed.

\subsection{Small circuits and the location of their selector}
We use the tree expansion and blocking of Zhu and Ren
\cite[Lemma 3.3 and Appendix C.2]{zr}. We spell out where the
circuit-dependent coefficients are used.
For a product $uv$ introduce the atom $(u-u(0))(v-v(0))$.
Inductively each nonconstant gate part is a linear form in inputs and
atoms up through that gate, by expanding the two constant terms.
Distribute the output down to leaves. A contribution to the selected
coefficients has an ordered full binary tree with $D$ leaves and a
bijection of rows to leaves. There are at most $(4D)^D$ choices by
the Catalan bound. For each fixed choice, sum the atom labels within
one contraction. A root takes the output coefficient. Each internal
edge carries the child label and uses its coefficient in the appropriate
input of the parent atom. A leaf uses the coefficient of its letter.
Invalid choices have zero coefficient. Repeated uses of the same
gate create distinct occurrences but use the same label alphabet of at
most $q^A$ possibilities. No factorial is divided out.

Detach a deepest subtree containing at least $b$ remaining original
leaves and replace it by a port with zero leaves. Repeat, including the
root if necessary. Each detached piece contains between $b$ and $2b$
original leaves, and at most $D/b$ internal edges are cut.
The final remainder has fewer than $b$ leaves. Choose
\[
 0<\lambda\le\rho/(16C),\qquad
 \sqrt b\ge32\sqrt2 A/\rho,\qquad m_0\ge4b
\]
with $b$ integral and $m_0$ even and sufficiently large for
\eqref{eq:color}. These choices are consistent since $C$ is independent
of both $b$ and $m_0$.
Put each piece, including the remainder, at
\[
 z=\frac{\lambda}{b}\sum_{l\in L}e_l
\]
where $L$ is its set of distinct regular colors. A color repeated
inside the piece occurs just once in this sum. Then
$\|z\|^2\le2\lambda^2/b$, and each regular row in the piece saves at least
\[
 \frac{\rho\lambda}{2b}(1-2b/m_0)-2C\lambda^2/b
       \ \ge\ \frac{\rho\lambda}{8b}.
\]
Supply leftover letters at zero and send them to their pieces at
total cost $O(m_0)$ in our units. The cut edges together cost at most
$2\lambda\sqrt{2/b}\,AD/b\le\rho\lambda D/(16b)$.

\field{Where the choice is made}
Fix the tree shape and the bijection of rows to leaves. Break ties in
the blocking rule independently of the circuit. Now every circuit
uses identical piece sites, identical wires after padding their index
alphabets with zeros, and identical encoding maps on the letters.
Only the local coefficient tables change. Give every piece the same
label $k$ specifying the circuit and let it use table $k$. Summing
that common label computes the sum over circuits. For example, two
pieces with tables $L_k,R_k$ and a joining wire $v$ give
\[
         \sum_k\sum_v L_k(x,v)R_k(v,y).
\]
Separate choices of $k$ on the two sides would introduce cross terms.
The label can stop at the pieces because applying the common row
maps to the resulting sum is linear. No external leaf needs to
receive $k$.

All piece sites are in the fixed $m_0$-dimensional color space,
in the ball of radius $\lambda\sqrt{2/b}$. Their width is at most
a constant $W_*\ge1$ independent of $D$, by Cauchy applied to the
Gaussian restricted to that space. Thus choosing among $q^{\gamma D}$
circuits costs at most $W_*\gamma D$. Choose $\gamma>0$ with
$W_*\gamma\le\rho\lambda/(64b)$. Only now do we sum at the
output leaves over the at most $(4D)^D$ shapes and assignments.
That selector costs $O(\sqrt{\ln D}\,D\log_q(4D))=o(1)$ as
$h\to\infty$, uniformly for $4\le D\le d$, since $w\ge d^2/2$.
For sufficiently large $D,h$ we have saved at least
$\rho\lambda D/(32b)$ in either construction.
Sending the circuit label all the way to the leaves would instead
charge it the output width, which can grow with $D$.

\subsection{The larger circuit}
We now use the simultaneous encoding \eqref{eq:combined}. The
following three-part decomposition and width estimate are due to
Zhu and Ren \cite[Lemma 3.2 and equation (53)]{zr}. We recall why
a shared gate is charged only once and where $1/2$ enters the bound.

For an intermediate polynomial and a subset of the rows, take the
coefficient array selecting one variable in each of those rows and
none elsewhere. Start at the output with all $D$ rows. Distribute
over linear combinations. At a multiplication gate, split the current
rows in all possible ways between its ordered inputs. If one input
receives more than $D/2$ rows, continue at that input and keep the
other factor outside. There is at most one such input. If neither
does, stop. A path reaching an affine input before stopping contributes
zero since more than $D/2$ rows are still requested.

At a stopping gate $v$ the two child sets $B_1,B_2$ and the outside
set $B_3$ form an ordered partition with all sizes at most $D/2$.
For a fixed partition the first two tables are determined by $v$.
Sum all the outside multipliers for paths reaching the same $v$
into one table on $B_3$. Thus each partition contributes
\[
             \sum_v F_{1,v}(y_{B_1})F_{2,v}(y_{B_2})F_{3,v}(y_{B_3}).
\]
There are at most $3^D$ partitions and one common label $v$ per
partition, of dimension at most the number of physical products.
Reusing a gate creates more paths, which change the third table.

Write $\mu=\mu_D$, $p_j=|B_j|/D$ and
$f_j=D^{-1/2}\sum_{i\in B_j}(e_i-\mu)$ in the private coordinates.
Let $S=\sum_j\|f_j\|^2=1-\sum_j p_j^2\ge1/2$. Then $\|f_j\|\le1/2$
and the three sites $f_j$ have width at most $2S$.
Indeed the width is half their perimeter. For three real projections
the range is half the sum of their three pairwise distances, and
the expected maximum is half the expected range by symmetry.
For any ordering $x,y,z$ of the three proportions the distance
for the first pair is bounded by
\[
 \sqrt{x+y-(x-y)^2}
 \le \frac12+\frac{2xy}{1-z}
 \le \frac12+2xy+4xyz.
\]
The first inequality is arithmetic-geometric mean applied to
$x+y$ and $z+4xy/(x+y)$, and $z\le1/2$ gives the second.
Since $(1-2x)(1-2y)(1-2z)\ge0$, we have
$xy+yz+zx\ge1/4+2xyz$. Summing the distance bounds gives perimeter
at most $8(xy+yz+zx)=4S$. This includes an empty outside part.

Put $\tau=\eps/(8C)$ and supply the letters of $B_j$ at
$\tau f_j/\sqrt D$. Their total linear term in \eqref{eq:private}
is $\alpha_P\tau S$. The sum of squared displacements is at most
$\tau^2/4$. The common label costs at most
$2S\tau(1/2-\eps)$. Each partition therefore saves at least
\[
 \tau S\big(1-\eps/4-2(1/2-\eps)\big)-C\tau^2/4
       \ \ge\ \eps\tau/2 .
\]

\subsection{One rank allowance on each cut}
Take a side $B$ of size $a$ and write $L=\sqrt{a(D-a)/D}$.
On either side $U$ place all its letters at
$z_U=\tau(\mu_U-\mu)$, where $\mu_U$ is the average of its basis
vectors. Both sites have norm at most $\tau$ and their distance is
$\tau/L$. The sum of $(e_i-\mu)\cdot z_U$ over the two sides is
$\tau$, since a side of size $u$ contributes $\tau(1-u/D)$.
The squared displacements similarly sum to $\tau^2$.

Factor the matrix across the cut, using one rank index between
the sites. Its cost is at most $\tau(1-\eps)g_D(a)/L$.
Since $L\ge\sqrt{1-1/D}$, this is at most $\tau(1-3\eps/4)$
for sufficiently large $D$, including singleton cuts. By
\eqref{eq:private} the net saving is at least
\[
           \tau(1-\eps/4)-C\tau^2-\tau(1-3\eps/4)
                    \ \ge\ \eps\tau/4 .
\]
This explains the dependence on both side sizes in the exponent.
The index is cheapest when the two sites can be close.

\subsection{Adding the three contributions}
The sum of small circuits already has a saving linear in $D$.
One last selector chooses between that whole sum, at most $3^D$
parts of the large circuit and at most $2^D$ cut terms. They all
have the same encoded output sites. In units of $w$ the selector
cost is $O(\sqrt{\ln D}\,D/w)=o(1)$ uniformly, leaving a saving of
at least $\eps\tau/8$ for sufficiently large $D,h$. Since the output
width is $O_{s,m_0}(\sqrt{\ln D})$, \eqref{eq:partial} gives the
second line of \eqref{eq:moving}. With just the small circuits use
the first encoding, of bounded width, to get the first line.
In both cases an additive reference exists by interpolation.
Choose $p_0\le 2\gamma$ small enough for both conclusions.
The inequality for a partial code uses $q^{-t/2}$ even when $E$
is a singleton. Dividing by $\sqrt{|E|}$ instead would fail for a
single monomial.

The numerical estimates extend by continuity at fixed budgets.
No continuity of spectral price is needed. This proves
Proposition~\ref{prop:move}. Taking $t=r$, $E=C$ and, for example,
$\eps=1/4$ proves Theorem~\ref{th:cuts} after decreasing its constant,
since $g_D(a)\ge\sqrt{\min(a,D-a)/2}$ and $D=2r$.
Moreover, before passing to the limit, Proposition~\ref{prop:sign}
applies to \emph{every} full code on grouped letters for $X^{\otimes n}$
with $n$ times the same saving. In detail, for any signed full code
$Y_0$ on the grouped alphabet, let $a_*=p_0t$ or
$p_0/\sqrt{\ln(2t)}$ according to the two cases in \eqref{eq:moving}.
Then
\[
  |\ip{Y_0}{X^{\otimes n}}|^2
       \le \big(q^{-2a_*} q^t \|X\|^2\big)^n .
\]
For each fixed $n$ this numerical inequality extends to closure
by continuity, even at zero. These are the signed power estimates
used in the formal reductions, after reducing constants.

\section{Contracting rows without losing the test}\label{sec:contract}
We prove \eqref{eq:ar} and Theorem~\ref{th:large} together.
The bound \eqref{eq:mix} follows by taking $\eps=1/4$ and omitting
the larger circuit. Fix the $D=2t$ moving positions $K$ from
Theorem~\ref{th:large}. Write a surviving tuple as $(a,b)$ with
$a$ on $K$ and $b$ on the $j$ stationary rows $J\setminus K$.
The case $j=0$ follows directly from \eqref{eq:moving}. Work first
with a finite sum $X$ normalized to norm one, and take $j\ge1$.

\field{The cost of a contraction}
Contracting the stationary positions by any product of linear
functionals costs at most $3^j$ times the original number of products.
For each stationary row $i$ substitute its prescribed scalars times
a variable $z_i$ and compute modulo $z_i^2$ for all such $i$.
The coefficient of the product of all $z_i$ selects exactly one
letter per stationary row with the prescribed weights. At each gate
keep all squarefree coefficients as polynomials on $K$. A product
requires one multiplication per ordered pair of disjoint subsets
of the stationary rows. Each row goes left, right or to neither
subset. Affine operations stay free, and the coefficient list of a
shared gate is computed only once.

Use Proposition~\ref{prop:move} with $A+1$ and $\eps/2$ in place
of $A,\eps$. Since $\log_q(3^j)=O(h^{-1/2})$, for large $h$ the
small circuits fit the new individual budget. The larger one fits
because
\[
 3^j q^{(1/2-\eps)\sqrt D}
       \le q^{(1/2-\eps/2)\sqrt D}.
\]
Thus the change in circuit cost is absorbed uniformly, even for
fixed $t$ above threshold. Choose $0<p\le\min(p_0,\eps/16,1/100)$
for these new parameters and allow $q^{pt}$ small circuits for now.
The constants used to contract the circuits may depend on the
other terms in the sum.

\subsection{Support levels and collisions}
Discard letters of $u_i$ below $q^{-2d}$ in magnitude. This removes
squared target mass at most $j q^{1-4d}$, since the omitted tuple
has the product distribution under $|V|^2$. Split each remaining
row by dyadic magnitude. There are at most $(2dw+2)^j$ product sets,
whose logarithm to base $q$ is $O(\ln(d)/d)$. On each set normalize
the restricted vectors. Write $N_i$ for their support sizes and
$N_*=\prod N_i$. Each normalized magnitude is at most $2/\sqrt{N_i}$.
Denote by $U'$ the resulting unit test with arbitrary phases on its
word projections. The original weights of these normalized tests are
at most one. It suffices to add their bounds and the square root of
the discarded mass.

In the rest of the level argument use only words whose omitted letters
lie in the chosen supports. Call two such distinct words competitors
if their moving tuples agree on
some $t$ moving rows. Put $H=\binom{2t}t$. For each word, the number
of competitors differing on exactly $l$ stationary rows is at most
\begin{equation}\label{eq:degree}
                   H\binom jl N_*^{l/j},\qquad 1\le l\le j .
\end{equation}
Indeed, fix the half agreement and the $j-l$ stationary agreements.
The $l$ omitted rows of smallest support complete these to $r$
positions. Their support product is at most $N_*^{l/j}$ by the
geometric mean. Zero differing stationary rows would force equality.

\subsection{Circuits alone}
On each stationary row keep each letter independently with probability
$\theta=(4HjN_*^{1/j})^{-1}$. Conditional on a word surviving, its
expected number of surviving competitors is at most
$H[(1+1/(4Hj))^j-1]\le1/2$ by \eqref{eq:degree}.
Isolated survivors give a partial code $E$ on the moving rows.
Contract $X$ by the product of independent signs on kept letters,
zero elsewhere, giving $Y$. Distinct stationary tuples have orthogonal
sign products in expectation. Hence $\E\|Y\|^2=\theta^j$.
Given the masks, testing a component $Y(a)$ against the sign product
for a surviving $b$ gives $\E_{\rm signs}|Y(a)|\ge|X(a,b)|$.
Consequently
\[
  \tfrac12\theta^j\sum_{\supp U'} |X|
       \le \E\sum_E |Y| \le q^{t/2-pt}\theta^{j/2}.
\]
The right inequality follows from \eqref{eq:moving} pointwise, then
Cauchy. Since $|U'|\le 2^j q^{-t/2}/\sqrt{N_*}$, the absolute overlap
is at most $2^{j+1}(4Hj)^{j/2}q^{-pt}$. The logarithm of the prefactor
to base $q$ is $O((d\ln d+dt)/d^2)=o(t)$ uniformly. Summing levels
proves \eqref{eq:ar} after decreasing $c$.

\subsection{Count the words before choosing phases}\label{sec:prefix}
We now turn to the mixed sum. There are two ways the contraction
can hurt us. A projection can remove too much of the test along the
way. At the end, many words can agree on the same half of the
moving positions. One count controls both problems. The argument
in this subsection, its use at each projection and the idea of
coloring all the survivors are due to
\texttt{@blueberryvertigo} \cite{prefixcomment}.

Keep the support level fixed. Order the stationary rows once and
for all. For the rest of the section put
\[
 n=N_*^{1/j},\qquad \theta=1/n,\qquad
 e=p/\sqrt{\ln(2t)}.
\]
Use this larger density in place of the one in Section~5.2.
Independently for every stationary row and every letter, keep
that cell with probability $\theta$. A word survives the first
$k$ masks if its letters in those $k$ rows are all kept.

\begin{lemma}[Counts after a prefix of masks]\label{lem:prefix}
For $0\le k\le j$, prescribe letters on any $b$ positions of $J$
outside the first $k$ stationary rows, with $t\le b\le r-k$.
Let $D_0$ count the words of this level satisfying the prescription
and surviving the first $k$ masks. Put $B_0=n^{r-k-b}$. For every
integer $u\ge1$,
\begin{equation}\label{eq:factorial}
       \E D_0^u\le (u!)^k B_0^u .
\end{equation}
Let $F$ be the maximum of $D_0/B_0$ over all these choices,
including the prefix length and prescribed letters. Then
\begin{equation}\label{eq:envelope}
   \|F\|_{L^2}\le \big((j+1)(1+q)^m\big)^{1/w}w^j=q^{o(e)} .
\end{equation}
\end{lemma}

\begin{proof}
Expand $D_0^u$ as a sum over ordered lists of words, with repetitions
allowed. Suppose we have specified the first $s$ words of a list.
Require their survival, leaving every cell they do not use
independent with its original probability. In particular we have
learned nothing about the failure of any other word.

At each masked row there are at most $s$ previously required
letters. Record which of those letters the next word uses, or
record that it uses a fresh letter. This gives at most $(s+1)^k$
patterns. If $a$ rows reuse letters, then $b+a$ positions are
specified. Since $0\le r-b-a\le j$, we can complete to $r$
positions using the $r-b-a$ smallest omitted supports. Their product
is at most $n^{r-b-a}$, so at most that many words fit the pattern.
Each such word needs $k-a$ independent fresh cells. Thus the
conditional expected count per pattern is at most
\[
                   n^{r-b-a}\theta^{k-a}=B_0 .
\]
For example, take $r=3$, $t=1$, $k=2$, $b=1$ and omitted support
sizes $1$ and $4$. Here $n=2$. With no reuse there are at most four
candidates, each needing two fresh cells. With one reuse the
singleton support already completes the word, and the remaining
fresh cell costs a factor of $1/2$. Reusing both letters permits at
most one word, including the possibility of a repeat. Each pattern
therefore contributes at most one, as predicted by $B_0=1$.

Multiply the bounds $(s+1)^k B_0$ for $s=0,\ldots,u-1$ to get
\eqref{eq:factorial}. For each prefix, allowing every position to
be either unspecified or assigned one of $q$ letters gives at most
$(1+q)^m$ prescriptions. Bound the $w$th power of the maximum by
the sum of the $w$th powers. Since $w=2h\ge2$,
\[
 \|F\|_{L^2}\le\|F\|_{L^w}
 \le\big((j+1)(1+q)^m(w!)^j\big)^{1/w}.
\]
Use $w!\le w^w$. The logarithm to base $q$ of the bound in
\eqref{eq:envelope} is $O((\ln w)/\sqrt w)$, since $m,j=O(\sqrt w)$.
This is $o(e)$ uniformly for $t_0\le t\le r$, with $p$ fixed.
\end{proof}

\subsection{The cost of projecting away a subspace}
Give every kept cell an independent random sign and magnitude
$\theta^{-1/2}$, and every other cell value zero. Denote the
resulting letter vector in row $i$ by $z_i$. Independent unit
phases of mean zero work as well. Choose an orthogonal projection
$P_i$ using only the preceding draws, put $Q_i=\mathrm{Id}-P_i$,
and assume $\operatorname{rank} Q_i\le R_*$. Put $v_i=P_i z_i$.
Write $L_z,L_v$ for contraction by the corresponding products of
bras. Only the $z$ branch retains the simple word count.

\begin{lemma}[Adaptive loss]\label{lem:adapt}
For the test $U'$ with any fixed phases, and any $X$,
\begin{equation}\label{eq:adaptive}
 \abs{\ip{U'}X-\E\ip{L_z U'}{L_v X}}
 \le 2^j\|F\|_{L^2}\sqrt{jR_*/q}\,
      \big(\|X\|^2-\E\|L_v X\|^2\big)^{1/2}.
\end{equation}
\end{lemma}
\begin{proof}
Just before step $i$, write the two arrays as matrices $M_i,N_i'$
with row index the letter at $i$ and column index all the other
remaining letters. They come from $U'$ using earlier $z$ draws
and from $X$ using earlier $v$ draws, respectively.
Given the past, $\E z_i z_i^*=\mathrm{Id}$ and
$\E z_i v_i^*=\E v_i v_i^*=P_i$. Thus the conditional expected
inner product after this row is $\ip{M_i}{P_i N_i'}$, and the
conditional expected squared norm on the second branch is
$\|P_i N_i'\|^2$. Subtracting these from their values before the
row and summing gives
\begin{align*}
 \ip{U'}X-\E\ip{L_z U'}{L_v X}
       &=\sum_i\E\ip{Q_i M_i}{Q_i N_i'},\\
 \|X\|^2-\E\|L_v X\|^2&=\sum_i\E\|Q_i N_i'\|^2 .
\end{align*}

To bound $M_i$, set $k=i-1$ and $W=q^t n^{j-k}$.
Each surviving word contributes at most
$2^j q^{-t/2}N_*^{-1/2}\theta^{-k/2}=2^j/\sqrt W$.
Count words with multiplicity even when they enter the same cell.
Fixing a row and another $t-1$ moving letters prescribes $b=t$
positions. Summing over those extra choices bounds the row count
by $q^{t-1}Fn^{j-k}=FW/q$. A column prescribes $m-k-1$ positions.
Since this is at least $r-k$, use any $r-k$ of them to bound the
column count by $F$.

For unit test vectors $f,g$, sum $|f(\text{row})|\,|g(\text{column})|$
over these words. By Cauchy the sum is at most
$\sqrt{(FW/q)F}$. Consequently,
\begin{equation}\label{eq:rowop}
 \|M_i\|_{\op}\le 2^j F/\sqrt q,\qquad
 \|Q_iM_i\|^2\le R_*4^j F^2/q .
\end{equation}
The second estimate sums the first over an orthonormal basis of the
rejected space, as in \cite[Section 7, (11)]{barez}. It holds for each
outcome. Although $F$ can depend on later masks, we never condition
the draw at step $i$ on $F$. Cauchy over rows and histories now
bounds the first telescope by
$(\sum_i\E\|Q_i M_i\|^2)^{1/2}$ times the square root of the second.
This proves \eqref{eq:adaptive}.
\end{proof}

\subsection{Finishing the mixed bound}
We apply the last-row rule of Barez \cite[Section 7]{barez} only
when a side of a product would disappear completely.
First consider an oriented cut $S$ that separates the moving rows.
A product contraction acts on its two factors separately. All
original cuts with $S\cap K=U$ give matrices on the same moving cut.
There are at most $2^j$ such choices of $S$. Writing $a=|U|$, the
combined rank is at most
\[
  2^j q^{(1-\eps)g_D(a)}
       \le q^{(1-\eps/2)g_D(a)}
\]
for large $h$, because $g_D(a)\ge1$. This accounts for both
orientations without identifying them.

For the other cuts one side consists solely of stationary rows.
Here $g_D(a)=1$. Expand each matrix into products and mark the last
row of its stationary-only side in each product. Use the whole
declared side even if its factor happens to be constant. At row $i$
contract every marked factor ending there against the earlier $v$
vectors on its other rows. Project away the span of the remaining
letter vectors. The total number of marked factors bounds the
codimension at every step. We can take
\[
 R_*\le 2^m q^{1-\eps}\le q^{1-\eps/2}
\]
for large $h$. Each marked factor vanishes identically.
Consequently $Y=L_vX$ satisfies the mixed bound in \eqref{eq:moving}
for every realization. The first bound on $R_*$ and
\eqref{eq:envelope} give
\[
  2^j\|F\|_{L^2}\sqrt{jR_*/q}
  \le 2^{j+m/2}\sqrt j\,\|F\|_{L^2} q^{-\eps/2}
  =q^{-\eps/2+o(1)} .
\]
By Lemma~\ref{lem:adapt} this suffices to control the test error,
since $\|X\|=1$.

It remains to test $Y$ against $L_zU'$. Apply the count once more,
now with $k=j$ and $b=t$, so $B_0=1$. For each of the $H$ moving
halves, at most $F$ surviving words have any one prescribed tuple.
Join two distinct survivors if they agree on some moving half.
The degree is at most $H(F-1)$ whenever there is a survivor.
Greedy coloring therefore takes at most $H(F-1)+1\le HF$ colors.
Inside a color, projection onto any moving half is injective.
In particular, each moving tuple comes from at most one word of
that color. This gives a partial code to which \eqref{eq:moving}
applies, with the same $Y$ for every color.

The magnitude per word is now at most $2^j q^{-t/2}$. Summing over
colors and then applying Cauchy in the probability space gives
\begin{align*}
 \abs{\ip{L_zU'}Y}&\le 2^j H F q^{-e}\|Y\|,\\
 \E\abs{\ip{L_zU'}Y}
    &\le 2^j H q^{-e}\|F\|_{L^2}\big(\E\|Y\|^2\big)^{1/2}
     \le q^{-e+o(e)} .
\end{align*}
Here we used the second telescope and $H\le 2^{2t}$. The count
handles every surviving word, including collisions, without any
independence between $F$ and $Y$.

Choose the phases of $U'$ to agree with $X$ on this level.
The absolute overlap on the level is bounded by the sum of the
last estimate and the projection error. Since $e\le\eps/16$ for
$t\ge2$, the projection error is smaller. Multiplication by the
number of levels costs only $q^{o(e)}$, and the discarded tail costs
at most $\sqrt{j q^{1-4d}}$. Thus for any fixed $0<\delta<1$ the
total is at most $q^{-(1-\delta)e}$ for sufficiently large $h$,
uniformly in $t$. Taking $\delta=1/2$ allows $c\le p/2$ in
\eqref{eq:large}. Normalize nonzero approximating sums and pass
to the limit. Together with the case $j=0$ and Section~5.2 this
proves Theorems~\ref{th:main} and~\ref{th:large}, decreasing the
common constant in Theorem~\ref{th:main} if needed.

\subsection{An alternative finite bound with fourth roots}\label{sec:alternative}
For a fixed alphabet it can be useful to control the projection
error without the maximum in \eqref{eq:envelope}. The following
second argument was also given by \texttt{@blueberryvertigo}
\cite{prefixcomment}. It requires a different phase law from the
random signs used above.

\begin{lemma}[Fourth-moment alternative]\label{lem:six}
Use independent uniform fourth roots of unity on the kept cells,
with the same magnitude $\theta^{-1/2}$. Then
\begin{equation}\label{eq:purity}
       \E\tr((M_iM_i^*)^2)\le 6^{i-1}/q .
\end{equation}
In \eqref{eq:adaptive} the coefficient of the square root of the
lost energy may then be replaced by $\sqrt j\,(R_*6^{j-1}/q)^{1/4}$.
\end{lemma}
\begin{proof}
For one earlier row the scalar identity is
\[
  \E[\overline z_a z_b\overline z_c z_f]
   =[a=b][c=f]+[a=f][c=b]+(\theta^{-1}-2)[a=b=c=f].
\]
Indeed the phase has zero first and second moments. Two distinct
matched pairs contribute one, and four equal indices contribute
$\E |z_a|^4=\theta^{-1}$. In the trace expansion the four matrix
entries have indices $(p,h),(p',h),(p',h'),(p,h')$, with the
second and fourth conjugated. The first pairing places an earlier
row on the $h$ side, the second on the $p$ side. The last term
fixes that row to one common letter in all four copies.

Fix such a choice for each earlier row. Suppose $\ell$ rows are
fixed, with values $\lambda$. The resulting matrix $D_\lambda$
is the unnormalized slice of $U'$ across the indicated cut.
Its first side contains row $i$ and the earlier rows assigned to
it, so it has $x$ stationary positions with $1\le x\le j-\ell$.
The other side contains all the moving positions. We claim
\begin{equation}\label{eq:slice}
                  \|D_\lambda\|_{\op}^2\le(4\theta)^\ell/q .
\end{equation}
Set aside the $\ell$ largest omitted supports. Their product is
at least $n^\ell$, so the squared modulus of their joint weight is
at most $(4\theta)^\ell$. Test the two sides against unit vectors.
Multiply the first vector by the weights of $j-\ell-x+1$ remaining
omitted rows and the second by the weights of the other $x-1$.
These counts are nonnegative and exhaust the remaining rows.
Including the fixed positions, the two enlarged index sets specify
\[
  \ell+x+(j-\ell-x+1)=j+1,\qquad
  \ell+(m-\ell-x)+(x-1)=m-1
\]
letters. The first assignment has at most $q^{r-j-1}=q^{t-1}$
extensions, by completing to $r$ positions. The second determines
at most one word since $m-1\ge r$. Before counting extensions, the
squared entries of each enlarged test vector sum to one by the
unit norms. Over compatible words the squared sums are therefore
at most $q^{t-1}$ and $1$. Cauchy gives
$q^{-t}(4\theta)^\ell q^{t-1}$, proving \eqref{eq:slice}.

For each choice of pairings and fixed rows the trace is summed over
$\lambda$. Use $\sum_\lambda\|D_\lambda\|^2=1$ and
$|\theta^{-1}-2|\le\theta^{-1}$ to bound the absolute contribution by
\[
 \theta^{-\ell}\sum_\lambda
       \|D_\lambda\|_{\op}^2\|D_\lambda\|^2\le 4^\ell/q .
\]
Each earlier row contributes weights $1,1,4$ in this sum, giving
\eqref{eq:purity}. Finally,
$\|Q_i M_i\|^2=\tr(Q_i M_iM_i^*)$.
Frobenius Cauchy followed by Cauchy in expectation bounds its mean
by $\sqrt{R_*6^{i-1}/q}$. The same two telescopes prove the stated
coefficient.
\end{proof}

\section{Derivatives and a common recovery map}\label{sec:deriv}
For positive inputs (called prices) put $Z(x)=\sum_{c\in C}\prod_i x_{i,c_i}$.
Let $D_S$ take one ordinary price derivative in each row of $S$, keeping
all choices of letters as an array. Thus $D_{[d]}Z=T$ and
$D_J Z=B u(x)$ for $u(x)=\bigotimes_{i\in I}x_i$.

\field{The cost of a derivative}
For scalar $C^m$ compositions we use real arguments. A holomorphic
function also works at a complex argument. For a rational circuit
$R$ regular gate by gate at the point, substitute
$x+zv$ with fresh variables on the measured rows and compute through
degree $m$ in $z$. The quotient of series $a,b$ with $b_0\ne0$ has
coefficients $(a_k-\sum_{i=1}^k b_i c_{k-i})/b_0$ recursively for $c_k$.
Thus the one-per-row array of the coefficient at degree $m$ is $D_JR$,
with no factorial since rows are distinct. For $H(R)$ with $H$ of
class $C^m$ near the value, first use the scalar Taylor polynomial with
its derivatives as constants. The total product cost is
$O((\mathrm{size}(R)+m+1)(m+1)^2)$. This also works with fixed
multiplicative changes at every gate and use. For circuits of size
polynomial in $n=dq$ fix $A$ sufficiently large once the size exponent
is known. Throughout the circuit comparisons in this section we then
use $c,t_0,h_0$ of Theorem~\ref{th:main} at that exponent, with
$h\ge h_0$ and $t_0\le t\le r$. The elementary marginal bounds below
hold on the wider range specified there.

\subsection{Removing a whole span of circuit errors}
Let $E=\bigotimes_{i\in I} E_i$ have dimension $P$. Let $\Pi$ project
orthogonally onto a span of at most $q^{ct}$ circuit arrays in
Theorem~\ref{th:main}, allowing individual limits. Every linear combination
is in the closure of the allowed sum by absorbing scalars at the output.
For each vector of a product orthonormal basis of $E$, apply
\eqref{eq:ar} to the projection of its image under $B$. Since
$\ip{Bu}{\Pi Bu}=\|\Pi Bu\|^2$, its squared norm is at most
$q^{t-2ct}$. The sum of these bounds controls the operator norm squared.
With $\eta=Pq^{-2ct}<1$ this gives
\[
  \sqrt{1-\eta}\,\|u\|\le q^{-t/2}\|(\mathrm{Id}-\Pi)Bu\|
       \le\|u\|\qquad(u\in E).
\]
In particular, for a list of at most $q^{ct}$ readings with $u(x_s)\in E$
and circuit derivatives in the span, for arbitrary complex $\lambda_s$,
\[
 \left\|\sum_s\lambda_s D_J(Z-R_s)(x_s)\right\|
   \ge \sqrt{1-\eta}\,q^{t/2}
           \left\|\sum_s\lambda_s u(x_s)\right\|.
\]
For two readings one can take $P\le2^j$. The inequality is relative even
when the two inputs are very close. Differentiating also in prescribed
directions in some omitted rows replaces their prices by those
directions. The circuit cost is still polynomial by extracting the
total order and contracting the extra rows as in Section~\ref{sec:contract}.
For the full derivative error flattened along $I$, take one span of
the circuit images of the $P$ product basis vectors. When $P\le q^{ct}$
the same lower bound holds for its least singular value on $E$.
In particular one can take the whole space if $j\le ct$.

\subsection{A separate estimate for products of marginals}\label{sec:marginals}
The following calculation does not use geometric inputs. For $1\le t\le r$ and probability
vectors $u_i$ put $p=q^{-t}B\bigotimes u_i$ and denote by $p_S$ the
marginal on $S\subseteq J$. For a partition $\pi$ of $J$ into nonempty
blocks of maximum size $b_*$,
\begin{equation}\label{eq:marginal}
 \prod_{S\in\pi}\|p_S\|
      \le q^{-\min(t,m-b_*)/2}\|p\|,\qquad
 \|p\|=q^{-t/2}\prod_i\|u_i\|.
\end{equation}
For $s=|S|\le t$ the marginal is uniform, and for $s\ge r$ its norm
equals $\|p\|$ by injectivity. This proves equality when $b_*\ge r$.
For $t\le s\le r$, choose any $s-t$ omitted rows $L$.
Condition on $I\setminus L$. With these fixed, $S$ determines the
word, and for each tuple on $L$ there are $q^t$ possibilities.
Averaging the conditional norm gives
$\|p_S\|\le q^{-t/2}\prod_{i\in L}\|u_i\|$.
When $b_*\le r$, $z=\sum_{S\in\pi}\min(|S|,t)\ge2t$ since either
all blocks are small or at least $t$ letters remain outside a largest
block. The choices of $L$ can be disjoint since they need $m-z\le j$
rows. Multiply the estimates and use $\|u_i\|\ge q^{-1/2}$ on the
$z-2t$ unused rows to get \eqref{eq:marginal}.

For complex unit product weights the matrix of $V$ across a cut of
sizes $k,l$ has operator norm at most $q^{-\min(t,k,l)/2}$. For a
side of size at most $t$ its rows are disjoint with uniform squared
mass. Otherwise adjoin respectively $r-k,r-l$ omitted rows to the
two groups. Pair the two unit test vectors with the corresponding
weights. Each has squared sum one over the code by half bijectivity,
so Cauchy gives $q^{-t/2}$.

\field{Comparison for cut products alone}
Suppose $X\ne0$ is a sum of $R$ cut products. Rephase $V$ entry by
entry to agree with $X$ wherever possible, giving a unit array $U$
with $|\ip{U}{X/\|X\|}|=\ov(V,X)$. The operator norm of each
flattening $M$ of $U$ is at most that of its entrywise absolute
value, by the triangle inequality applied to a pair of unit test
vectors. The preceding calculation applies to $|V|$, so for every
proper nonempty cut $\rho_S=MM^*$ has trace one and largest eigenvalue
at most $1/q$. Barez \cite[Theorem 3, Section 10]{barez} therefore gives
\[
  \ov(V,X)^4\le R\sum_{S}\tr(\rho_S^2)
      \le R(2^{m-1}-1)/q,
\]
counting one orientation per cut. Continuity gives the same estimate
in the closure. For $R\le q^c$ with small $c$, this is stronger than
the restriction of \eqref{eq:mix} to these products. The total count
matters here. At $R=q$ even an arbitrary array can be written by
slicing one row. This comparison alone gives no control of a circuit
sum added to the products, or of the larger budgets on balanced cuts
in Theorem~\ref{th:cuts}.

\field{Applying the marginal estimate}
Let $W_x=\sum_{i\in J}\ln(\max_a x_{ia}/\min_a x_{ia})$. With $s$
blocks, at prices one on $J$, $D_S Z/Z$ is the corresponding marginal
for the normalized omitted prices. Scaling each measured row by a
common factor cancels in the following ratio. Set the minima to one.
$Z$ cannot decrease, $D_JZ$ stays fixed, and each measured row is
undifferentiated $s-1$ times in the numerator. Thus
\[
 \frac{\|Z^{1-s}\bigotimes_{S\in\pi}D_S Z\|}{\|D_J Z\|}
        \le e^{(s-1)W_x} q^{-\min(t,m-b_*)/2}.
\]
Suppose $F'(Z)\ne0$, $W_x\le(t/(8m))\ln q$ and
$|Z^{s-1}F^{(s)}(Z)/F'(Z)|\le s!q^{(s-1)t/(8m)}$ for $2\le s\le m$.
For a smooth scalar $F$ at $Z$, the partition chain rule yields
\[
 \|D_J F(Z)/F'(Z)-D_JZ\|\le m^{2m}q^{-1/4}\|D_JZ\|.
\]
Indeed $\min(t,m-b_*)\ge(s-1)t/m$ and is at least one for $s\ge2$.
There are at most $m^m$ partitions and $s!\le m^m$. For a logarithm
the oscillation allowance doubles. In particular an upper bound $K$
on each measured row ratio suffices there if $t\ge8\log_2 K$, since
$m^2\le 2\log_2 q$. Powers with $0<|\lambda|\le
q^{t/(8m)}$ satisfy the derivative condition by multiplying the
factors $|\lambda-i|$. In the range of Theorem~\ref{th:main}, subtract
$D_J H(R)$ from $D_J F(Z)/F'(Z)$ with $H$ of class $C^m$ near $R(x)$
and the Taylor circuit of individual product cost at most $q^A$.
The span estimate with $P=1$ gives a remaining norm of at least
$(\sqrt{1-q^{-2ct}}-m^{2m}q^{-1/4})\|D_J Z\|$.

\subsection{Arbitrary positive prices}
A stronger lower estimate needs no oscillation restriction. Let
$f(x)=F(x,Z(x))$ with $F$ of class $C^m$ near this point. Write
$D_J^x$ for differentiation with the scalar argument frozen. Then
\begin{equation}\label{eq:frozen}
 D_J f=F_z Bu(x)+D_J^x F+
       \sum_{\varnothing\ne S\subsetneq J} D_S Z\otimes A_S
\end{equation}
for complementary arrays $A_S$. Here $J$ is the measured set, with $t$ in the range of Theorem~\ref{th:main}. To see this, expand the Taylor
polynomial in the price increments and $Z(x+v)-Z(x)$. Terms with no
scalar increment give the frozen derivative. A scalar increment using
all rows gives the first term. Otherwise distinguish the first scalar
increment and group by its nonempty proper set of rows. All remaining
factors depend on the complementary letters only.

Assume $D_J^x F$ is within the arithmetic allowance of \eqref{eq:mix},
including closure. Since $2^m\le q^c$ eventually, the last two terms
together are allowed there. Put $\eta=q^{-2c/\sqrt{\ln(2t)}}$.
The distance from $F_z Bu$ to the line spanned by their sum gives
\[
          \|D_Jf\|\ge\sqrt{1-\eta}\,|F_z|q^{t/2}\prod_{i\in I}\|x_i\|.
\]
This covers $F(x,z)=H(R(x),z)$ by the Taylor circuit above.
In particular let $R$ be a gatewise regular rational circuit with
$R(x)>0$ and polynomial size in $n$, with $A$ chosen to cover the
Taylor circuits as above. Write $g=R/Z$. Substituting $R/z$ and $\ln(R/z)$
respectively gives
\[
 \min\{(Z/g)\|D_Jg\|,\, Z\|D_J\ln g\|\}
       \ge\sqrt{1-\eta}\,q^{t/2}\prod_{i\in I}\|x_i\|.
\]
For $\psi(\ln g)$ the second bound gains $|\psi'(\ln g)|$ on its
right side. No assumption on scalar accuracy was used.

\field{One inverse for many measurements}
Fix $I,J$ and the code across all readings. Suppose the frozen
arrays lie in one span of at most $q^{ct}$ allowed circuit arrays.
For each nonempty proper $S\subsetneq J$ let $E_S$ be the span of
the $D_S Z$ over the readings, and assume
$\sum_{\varnothing\ne S\subsetneq J}\dim E_S\le q^c$. Add to the circuit span
each $E_S$ tensored with the entire complementary space. Every member
obeys the mixed budget by expanding its left factors in a basis.
Project onto this combined space by $\Pi$. The product basis argument
gives $\|\Pi B|_E\|_{\op}^2\le P\eta q^t$. If $P\eta<1$, invert
$(\mathrm{Id}-\Pi)B|_E$ on its image and extend by zero on the
orthogonal complement. Precompose with $\mathrm{Id}-\Pi$. This gives
one linear map $L$ with
\[
 L D_J f=F_z u(x),\qquad \|L\|_{\op}\le q^{-t/2}/\sqrt{1-P\eta}
\]
whenever $u(x)\in E$. Two readings need $P\le2^j$. On a $k$-dimensional
affine price space, $P\le(k+1)^j$ suffices and
$\dim E_S\le\binom{k+d}k$ by polynomial dependence. These two costs
fit for $k=O(d)$. A common circuit span for infinitely many readings
requires a separate argument.

\section{One detector on an affine family}\label{sec:detector}
Use $D=D_{[d]}$ here. Fix one circuit $R$ with its positive constants
for the whole family, using binary addition, multiplication and division.
Allow independent
multiplicative factors on leaves, gate outputs and operand uses.
Price derivatives hold these factors fixed. Let $n=dq$ and fix
$C_0,b\ge1$. Suppose the graph size is at most $n^{C_0}$ and the
set $\Omega$ of joint prices and factors lies in an affine space of
dimension $k$ in those ordinary coordinates. At each point require
absolute natural logs of the coordinates at most $n^{C_0}$,
$1/2\le g=R/Z\le2$, and a bound $n^{C_0}$ on the absolute row sums
of all gate log gradients in log prices and independent log faults.
More explicitly, for the vector $v$ of all these ambient log coordinates
and each node value $R_i$, require
$\max_i\sum_j|\partial\ln R_i/\partial v_j|\le n^{C_0}$.
This includes an independent output factor for every addition, even
if $\Omega$ holds some factors fixed. A bound on derivatives along
the affine space alone would not control individual gate perturbations.
Wire nodes may be included with a fixed polynomial enlargement.

\begin{proposition}\label{prop:detect}
For some $\kappa,c'>0$ depending only on $C_0,b$ and all large $h$,
if $k\le\kappa d$ there is one real unit array $U_0$ such that throughout
$\Omega$, with $\eta=q^{-c'/\sqrt{\ln d}}$,
\begin{align*}
 \ip{U_0}T&\ge\sqrt{M(1-\eta)},\\
 |\ip{U_0}{D R}|+|\ip{U_0}{D\ln R}|&\le e^{-n^b},\\
 \abs{\ip{U_0}{-(Z/g)Dg}-\ip{U_0}T}&\le e^{-n^b},\\
 \abs{\ip{U_0}{-Z D\ln g}-\ip{U_0}T}&\le e^{-n^b}.
\end{align*}
\end{proposition}
\begin{proof}
Write $H\ge1$ for the polynomial gradient bound including wire nodes.
At an occupied center use complex relative displacements of modulus
at most $\tau=1/(4096H^2)$. Each input log change is at most $2\tau$.
In topological order, log multiplication and division are linear.
At addition with nominal first share $s$, the log change before the
output fault is $\ln(se^a+(1-s)e^b)$, where $a,b$ are operand log
changes. For $|a|,|b|\le D_*\le1/4$, its difference from $sa+(1-s)b$
is at most $8D_*^2$. Indeed $|e^a-1-a|\le e^{1/4}|a|^2/2$ and
$|\ln(1+z)-z|\le |z|^2/(2(1-|z|))$ for $|z|<1$, here
$|z|\le e^{D_*}-1$.

The triangular linear system propagates each such residual exactly as
an independent log output fault at that node. Its transfer columns
are the nominal derivatives in the hypothesis, including all reuse.
Thus for the maximum log change along a radial segment we have
$D_*\le 2H\tau+8HD_*^2$ while $D_*\le1/4$. A first crossing of
$1/(32H)$ contradicts this inequality. At these displacements every
normalized sum stays within $e^{1/4}-1$ of one and all denominators
stay nonzero. The recursive branches through the center therefore
extend holomorphically on the polydisc. In particular the output
log changes by less than one.

Cut each coordinate interval by a multiplicative grid of ratio
$1+\tau/16$. This uses polynomially many hyperplanes in total since
the log ranges and $\tau^{-1}$ are polynomial. The induced cells
including faces number at most $n^{O_{C_0}(k+1)}$. Indeed choose up
to $k$ independent equalities defining a face's affine hull and use
the hyperplane region bound $\sum_{i=0}^k\binom{N}i$ there for $N$
hyperplanes, obtained by induction on the last hyperplane.
Take one center in $\Omega$ per occupied cell. For any displacement
$u$ to a point in the cell the segment with complex parameter $|z|\le2$
remains within half of the relative polydisc about its center.
There is still room for simultaneous price circles of radii
$\tau x_i/4$ at the center's scale. Since $Z\le M e^{d n^{C_0}}$
and $Z\ge M e^{-d n^{C_0}}$ at the center, Cauchy's formula bounds
both derivative arrays along the segment by $\exp(\mathrm{poly}(n))$
in Frobenius norm. This includes the reciprocal circle radii and
$q^{d/2}$ from the number of entries.

Truncate at $z=1$ through a polynomial order $L_0$ chosen so that
the geometric tail $2^{-L_0}\exp(\mathrm{poly}(n))$ is at most
$e^{-2n^b}/[100(1+M e^{d n^{C_0}})]$ for each array. An order $l$
coefficient depends polynomially on the $k$ displacement coordinates
and spans dimension at most $\binom{k+l}l$. Choose a basis of actual
evaluations. Each is a circuit array by truncation in $z$ and in a
second parameter multiplying fresh price variables, at orders $L_0,d$.
Convolution and triangular inversion take polynomially many products.
For the logarithm expand around the positive constant through total
degree $L_0+d$. Thus both arrays are uniformly approximated in a
common real span of at most $n^{C_2(k+1)}$ arrays of cost $n^{C_1}$,
where $C_1,C_2$ depend only on $C_0,b$.

Take $A\ge2C_1+1$ and then $\kappa$ small enough to fit the circuit
count of Theorem~\ref{th:cuts}. For each proper nonempty $S$ add
the span of $D_S Z$ tensored with all complementary arrays. Its left
dimension is at most $\binom{k+d-|S|}k\le2^{k+d}\le q^c$ eventually.
Project $T$ onto the perpendicular complement of the full real sum
and normalize. By Theorem~\ref{th:cuts} its original projection onto
the sum has squared norm at most $M\eta$. The resulting $U_0$ therefore
has the first claimed property and kills both approximating spans.
In $D R=D(gZ)$ all proper split terms are killed, leaving $gT+Z Dg$.
Likewise $Z D\ln Z$ differs from $T$ only by proper split terms.
Use $1/g\le2$ and the upper bound on $Z$ to absorb the two tails. This also covers a finite union of such families if
the combined numbers of circuit basis evaluations and the total left
dimension for each cut still fit their respective budgets.
\end{proof}

\field{Exact formal shares}
At one fixed price normalize every gate's series in ordinary price
increments by its base value. At additions use the combination
$s_i A+(1-s_i)B$ of normalized operands, now allowing formal scalars
$s_i$. Products and quotients retain constant term one, and the
output is multiplied by its fixed base value. If $D_0$ is the maximum
number of additions on a path, the order $l$ coefficients have total
share degree at most $lD_0$. Induct using the local path bound at each
gate. Multiplication and series inversion add the orders of the
factors, and an addition costs one extra degree for $l\ge1$. The
constant term stays fixed. The same degree bound holds for the
logarithm by its truncated expansion.

If polynomials of degree at most $dD_0$ restricted to a collection of
share settings span dimension at most $q^{cd}/2$, the two full derivative
families together have a basis of at most $q^{cd}$ circuit evaluations.
Use Theorem~\ref{th:cuts} as above, with $A$ covering the truncated
series. For complex settings use the real and imaginary parts. A
real combination of the two parts of one evaluation uses that circuit
and its conjugate in one circuit of at most twice the cost. The
detector kills both families exactly. At actual settings with the
base values preserved, both normalized readings equal $\ip{U_0}T$
exactly. For $0<p,s<1$, a change of share from $p$ to $s$ at an addition
is realized by multiplying its two incoming operand uses by $s/p$ and
$(1-s)/(1-p)$ respectively.
This leaves the base sum unchanged. No assertion about a prescribed
fault radius follows. Polynomial maps of at most $\kappa d$ parameters
with degrees bounded by a fixed polynomial in $n$ meet the dimension
condition for small enough $\kappa$ by counting monomials.

\section{Can projection erase the error?}\label{sec:compression}
From here take a linear full code over $\F_q$ and $0\le j\le r$ unless
stated otherwise. For a full array $X$ define
\[
 G=B^*X_{J\mid I},\qquad P_B=q^{-t}BB^*,\qquad Y=P_B X_{J\mid I}.
\]
Thus $P_B$ is the orthogonal projection onto the column space of $B$.
If $G=q^t\mathrm{Id}$ then $Y=B$. More generally, $Y=q^{-t}BG$ and
\begin{align}
 \|Y\|&=q^{-t/2}\|G\|,&
 \|Y-B\|&=q^{-t/2}\|G-q^t\mathrm{Id}\|,\nonumber\\
 \sum_{y,l}|B_{y,l}Y_{y,l}|&=\sum_l |G_{l,l}|,&
 \ip B Y&=\tr G .\label{eq:diag}
\end{align}
Each identity follows from the $q^t$ disjointly supported entries
per column, with each column of $Y$ constant on the support of any column of $B$.

\begin{lemma}[Cost of projection]\label{lem:project}
The operator $P_B$ is a sum of $q^{2t}$ products of row-local linear
maps on $J$. Each product preserves the individual circuit cost.
\end{lemma}
\begin{proof}
Let $D$ be the restriction of $C$ to $J$ and $H$ the restriction of
its words that vanish on $I$. They are linear of dimensions $r,t$,
and the column supports are precisely the cosets of $H$ inside $D$.
Average translations by $H$ and multiply by $\ind_D$. The latter
indicator is the average of all additive characters trivial on $D$.
There are $q^t$ such characters since the quotient has that size.
Indeed take an additive prime-field basis and use dot products in the
quotient with a primitive root of unity. At every nonzero quotient
point translation by a character nontrivial there makes the sum zero.
Both translations and character multiplications factor by row. A
linear map on a row is applied to the coefficient array by the
transposed variable substitution on that row. This preserves every
row degree, so unwanted monomials cannot contribute.
\end{proof}

\begin{theorem}[Compressed diagonal]\label{th:diag}
For each fixed $A\ge1$ there is $c_0>0$ such that for all large $h$, if
$t\le c_0d$ and $X\in\overline{\A_A([d],q^{c_0d})}$ then
\[
 \sum_l |G_{l,l}|\le q^{-c_0d}q^{j/2}\|G\|,\qquad
 \|G-q^t\mathrm{Id}\|\ge\sqrt{1-q^{-2c_0d}}\,q^{t+j/2}.
\]
The first inequality holds also for $G$ times any tensor product of
linear endomorphisms on the rows in $I$. In the second one may replace
the identity by any diagonal unitary.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:project} the count for the projected full array
is at most $q^{2t+c_0d}\le q^{3c_0d}$. Use \eqref{eq:ar} on all $d$
rows, with its parameter $r$ in place of $t$. Choose $c_0\le c/8$.
Then $\sum |BY|\le q^{r/2-cr}\|Y\|$ where the product inside the
sum is entrywise. Substitute \eqref{eq:diag}, using $r-t=j$.
Right multiplication uses row substitutions on $I$. For the distance
use the squared cosine bound with any diagonal of phases and project
onto the line through $G$, treating zero separately.
\end{proof}

If every diagonal entry equals $q^t$, the squared off-diagonal mass is
at least $(q^{2c_0d}-1)q^{2t+j}$. In particular, if
$q^{-t}B^*D_JR(x)=u(x)$ identically on an open set of prices in $I$
with the other prices fixed, differentiating once in every free row
would give $G=q^t\mathrm{Id}$ for $X=D_{[d]}R$. This is impossible
in the stated regime for a small regular rational circuit. Such
differentiation would not be justified by approximate values.

\subsection{One prescribed positive reading}
For even retained length the following shortening is the one used by
Zhu and Ren \cite[Lemma 4.9]{zr}. We also need odd lengths and a
bound that persists on moving the pinned weights into the interior.
For this test first allow any $j$ with $m=d-j\ge2$ and any full code.
Pin $s=\lfloor j/2\rfloor$ of the omitted letters to specified values,
using unit coordinate vectors there and all ones on the other omitted
rows. Call the product $u_0$. The compatible words number $q^{r-s}$,
where $r-s=\lceil m/2\rceil$. Every $\lceil m/2\rceil$ positions
of $J$ project bijectively since the pins complete them to $r$ rows.
Thus $Bu_0$ is an indicator. For even $m$ it is a full code.
For odd $m$ fix one letter on $J$ in turn. Each of the $q$ slices is
a full code on $m-1$ rows.

It follows that for some $c_1>0$, all $m$ above a fixed threshold
depending on $A$, and all large $h$,
\begin{equation}\label{eq:pins}
       \ov(Bu_0,Y)\le q^{-c_1m},\qquad
       0\ne Y\in\overline{\A_A(J,q^{c_1m})}.
\end{equation}
Use \eqref{eq:moving} at $2\lfloor m/2\rfloor$ rows. A slice is
obtained by taking the linear coefficient in a new variable at the
chosen letter, increasing the individual exponent to at most $A+1$.
Sum the slice bounds by Cauchy over the norms on both sides, with
no extra factor of $q$. This argument uses no completion on partial
codes. Unit phases on the unpinned weights also preserve the bound.

Return to the linear code with $j\le r$. Take $t\le c_2d$ and
$X\in\overline{\A_A(J,q^{c_2d})}$. Set $v=q^{-t}B^*X$.
Then $Bv=P_B X$ costs at most $q^{3c_2d}$ summands, which fits
\eqref{eq:pins} if $c_2\le c_1/6$ since $m\ge d/2$. Repeated disjoint
supports give $\ov(u_0,v)=\ov(Bu_0,Bv)$ for nonzero $v$.
Replace all zero pin prices by $q^{-d}$ and call the resulting
positive product $u$. Its entries come from prices of polynomial bit
length. Direct calculation gives
\[
  \frac{\|u-u_0\|}{\|u_0\|}
   =\sqrt{(1+(q-1)q^{-2d})^s-1}\le2\sqrt{dq}\,q^{-d}.
\]
Since $\|u\|\ge\|u_0\|$, reducing $c_2$ to at most $1/8$ if needed,
we obtain for all $\alpha\in\C$
\[
   \sum_l|u(l)v(l)|\le q^{-c_2d}\|u\|\|v\|,\qquad
   \|\alpha v-u\|\ge\sqrt{1-q^{-2c_2d}}\,\|u\|.
\]
For $X=D_J R$ this is an obstruction at one set of undifferentiated
prices, even after projection, with arbitrary positive remaining
prices. It permits choosing the circuit after seeing the pin values.
At $j=r$ and all omitted prices equal to one, $Bu$ is all ones and is
easy. The prescribed weights matter.

There is also a neighborhood estimate. For product $u=\bigotimes x_i$
with nonzero factors, let $S$ be the pin positions and $U=I\setminus S$.
Sum \eqref{eq:pins} over assignments to $S$, using suprema on $U$
and $\|u_0\|=q^{|U|/2}$. For nonzero $v$ this gives
\[
 \ov(u,v)\le q^{-c_1m}
 \prod_{i\in S}\frac{\|x_i\|_1}{\|x_i\|_2}
 \prod_{i\in U}\frac{\sqrt q\,\|x_i\|_\infty}{\|x_i\|_2}.
\]
Each factor is at most two if other prices at a pin are at most
$1/q$ times its designated price and each unpinned row varies by a
factor at most two. The loss $2^j$ is absorbed by the earlier slack.
Even outside the projected range, replacing zero prices by $q^{-d}$
changes $Bu_0$ by norm at most $q^r q^{-d}$ by summing the contributions
of all extra words. This also preserves the unprojected conclusion
with a smaller exponent.

\section{Related results and limits of verification}\label{sec:status}
\field{Comparison with earlier work}
Zhu and Ren \cite{zr} prove exact and border lower bounds over
arbitrary fields, even for nonlinear supports and arbitrary nonzero
coefficients. The leading constant $1/2$ in the square-root exponent
for one circuit comes from their work. We use their three-part
decomposition and their analysis of grouped leaves and median heights
\cite[Lemmas 3.2, 3.3 and 6.3, (53) and Appendix C.2]{zr}.
Border exclusion alone gives no rate of decay for the best cosine.
Liu \cite{liu} controls support defects by half projections. Ju
\cite[Theorems 1 and 2]{ju} treats ordinary tensor rank under structured
integer errors on partial codes. Small norm errors here can occupy
every off-code entry and have arbitrary complex values.

Theorems~\ref{th:main} and \ref{th:cuts} appeared in the first
version of this paper. Theorem~\ref{th:large} allows the larger
circuit, the original list and a rank allowance on every cut in one
comparison after weighting. The order of summation matters. Forming a
local sum before applying common maps has a precedent in
\cite[Section 8]{atg}. Here we select the small circuit at bounded
width and pay the larger width only for combining the resulting
trees, the three-part terms and the cuts.

The geometry and the use of a box, probes and a selector come from
\cite{atg}. Its shared-label correlation theorem treats a different
target. Rao \cite{rao} gives fidelity bounds for shared labels in
post-selected circuits. The price-gap argument of Zhu, Ren and Liu
\cite[Section 7]{zrl} already handles cancellation and relative error
for prescribed cuts of graph tensors. Zhan \cite[Theorem 1.1 and
Lemma 2.1]{zhan} gives a sharp fidelity threshold for two cuts of a
four-party linear erasure code. Wang \cite[Theorem 2]{wang}
proves a fidelity estimate for coherent sums of pairwise resources
for linear half-rate codes. Section 4 of that paper already obtains
a logarithmic fidelity penalty before inserting the resource budget.
Translations and dual characters there use linearity. In
Proposition~\ref{prop:sign} we project onto orthogonal components
and compare the signed support to an additive reference with matching
free decisions. The target need have no translation symmetry. We use
a single placement serving small arithmetic trees and all cuts. The
circuit cost counts shared product gates. Converting that cost to a
uniform saving for all branches is essential. Diao \cite{diao,diaog} studies
the evaluation of stabilizer states via abelian codes and extends
the subgroup price formula to finite groups. Labib and Russo
\cite{lr} use planar tensor stability in approximate stabilizer rank.

Barez \cite[Sections 7 and 10]{barez} projects away factors at
their last row and obtains a stronger rate for cut products alone
in \eqref{eq:mix} (Section~\ref{sec:marginals}). Our contraction also
preserves the test against the remaining mixed sum.
Lemma~\ref{lem:adapt} uses telescopes related to sequential
measurement bounds \cite{gao,ov}. The count in \cite{prefixcomment}
controls the operator norm in \cite[Section 7, (11)]{barez}
and collisions on moving halves. Section~\ref{sec:alternative} adds
a term for four equal letters to the two Gaussian pairings of
\cite[Lemma 6.1, (9)]{barez}.

\field{Weighted completion}
Potapov \cite{potapov} embeds a partial code into a larger alphabet.
Lemma~\ref{lem:switch} gives a direct switching proof with a fixed
fraction of the weight and no alphabet enlargement. Its existence
conclusion also follows by thinning and applying Keevash
\cite[Definition 1.6 and Theorem 1.7]{keevash}. Here are the details.
For $t=1$ complete a matching. For fixed $t\ge2$ let $H$ be the
complete $t$-uniform hypergraph on $2t$ vertices and replace each
vertex by a part of $Q=|A|^n$ letters. Words specify partite copies of
$H$, edge-disjoint by half-injectivity. Retain each requested copy
independently with a sufficiently small fixed probability $\delta$
and delete its edges from the complete blowup. The remainder is
$H$-balanced since each deleted copy preserves the extension
equalities. With probability $1-o(1)$ every transversal $(t-1)$-tuple
loses at most $2\delta Q$ neighbors in each remaining part, by a
binomial tail bound and a union bound over $O_t(Q^{t-1})$ choices.
Thus each part density is at least $1-2\delta$. For any fixed list
of $k$ links in the typicality condition the common neighborhood
has size between $(1-2k\delta)Q$ and $Q$, as does the product of
the corresponding densities times $Q$. This gives the required
typicality by choosing $\delta$ small for the bounded list lengths
before taking $Q$ large. Keevash decomposes the remainder, producing
a full code together with the retained words. Counting zero on failure,
the expected retained weight is at least $(\delta-o(1))$ times the
total. For bounded $Q$, translate a reference code through a heaviest
word.

\field{Verification}
The accompanying Lean development checks the subgroup flattening
rank, its expression by ordered increments after integration under
a symmetry hypothesis, finite share and grid calculations, weighted
switching, marginal inequalities, the adaptive fourth moment and
loss estimate, and algebraic projection identities.
For the revision, Lean proves \eqref{eq:factorial}, the product
sampling law and the finite bound in \eqref{eq:envelope} for the
family of prescriptions. It derives the matrix estimates from row
and column counts and the adaptive loss inequality from the two
telescopes and a rejection bound. A weighted greedy estimate gives
the same factor as coloring. Matching the prescriptions to the
matrices, assembling the comparison and evaluating the asymptotic
rates are written steps. The separate fourth-root argument is formalized
through the adaptive loss bound for the elimination plan, including
the factor $6^{j-1}$ in Lemma~\ref{lem:six}.

The check of a numerical integral does not prove that the integral
is a spectral value. The proofs of the spectral inputs are taken
from \cite{atg}. Their application in Proposition~\ref{prop:sign},
the Gaussian savings and the circuit tree pricing in
Section~\ref{sec:prices} are written arguments. The fixed-power
extension to arbitrary finite abelian groups in
Section~\ref{sec:partial} is also a written argument.

The formal reductions use two signed power estimates from the end of
Section~\ref{sec:prices}. In the file \texttt{Headline.lean},
\texttt{Candidate.headline} takes \texttt{SignedMoving} and
\texttt{SignedPerSplit} as hypotheses. It gives both inequalities
of Theorem~\ref{th:main} with common constants and thresholds, and
an even-length version of Theorem~\ref{th:cuts}. The statements
square both sides of the comparison and clear the norms. With the
same hypotheses Lean derives further array
comparisons, recovery on a supplied span, and the compressed diagonal
and positive pin bounds. The formal stationary result also requires the
corresponding estimate on joint contractions. The formal proofs and
the written proofs sometimes use different sampling or grouping
arguments and can give different admissible constants. Smooth and
rational Taylor recursions, analytic stability on the affine family,
and the neighborhood refinement are justified in the text.
For Theorem~\ref{th:large}, \texttt{Growing.lean} proves a further
implication. Its hypothesis \texttt{LargeMoving} is the partial-code
estimate of Proposition~\ref{prop:move} for one larger circuit and
at most $q^{1-\eps}$ cut products in total. The conclusion
\texttt{LargeContraction} allows one such circuit and rank
$q^{1-\eps}$ on each oriented cut after weighting, including limits.
The proof of the hypothesis, the simultaneous extra list of small
circuits and the larger cut-dependent ranks are written arguments.
A proof of an implication in Lean leaves its hypotheses to be checked.

\field{Contributions}
William Bergamo directed the investigation, designed and refined the
research prompts, redirected the search when approaches stalled, and
selected the connected results and verification criteria.
In a public reply on Study 011, \texttt{@blueberryvertigo}
\cite{prefixcomment} contributed the prefix moment argument,
the row and column estimates, the use of all surviving words and
the sharper fourth-moment calculation in Section~\ref{sec:contract}.
OpenAI Astra was used extensively for the mathematical arguments,
writing, Lean proofs and literature review. This preprint has not
been peer reviewed.


\clearpage
\begin{thebibliography}{99}
\raggedright
\bibitem{atg} OpenAI.
\emph{Arithmetic tensor geometry}. 9 December 2026.
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Arithmetic-tensor-geometry-December-11-2026/build/main.tex}{Source at revision d8a83e9}.
See Theorems 5.8 and A.1 and Lemmas 7.1 and 8.2.

\bibitem{barez} S. Barez.
\emph{All cuts at once. Asymptotic partition rank and simultaneous quantum smoothing}.
\href{https://hexagonmath.org/pdf/2612.06905v1}{Hexagon 2612.06905v1}.

\bibitem{prefixcomment} \texttt{@blueberryvertigo}.
\emph{Comment on the adaptive projection argument for Study 011}.
30 December 2026.
\href{https://github.com/bugduino/astra-papers/issues/1#issuecomment-8234833825}{Astra Papers, issue 1, comment 8234833825}.

\bibitem{zr} Z. Zhu and J. Ren.
\emph{General Arithmetic Circuit Lower Bounds for the Nisan--Wigderson Polynomial}.
\href{https://arxiv.org/abs/2612.29936v2}{arXiv:2612.29936v2}.

\bibitem{liu} Y. Liu.
\emph{Superpolynomial arithmetic lower bounds for subset sum polynomials}.
\href{https://hexagonmath.org/pdf/2612.06384v1}{Hexagon 2612.06384v1}, Lemma 4.

\bibitem{zrl} Z. Zhu, J. Ren and Q. Liu.
\emph{Sharp Two-Cut Trade-offs and Three-Cut Separations for Restricted Partition Rank}.
\href{https://arxiv.org/abs/2612.31998}{arXiv:2612.31998}.

\bibitem{wang} Z. Wang.
\emph{Coherent sums of pairwise resources for half-rate linear MDS tensors}.
\href{https://hexagonmath.org/pdf/2612.04691v1}{Hexagon 2612.04691v1}.

\bibitem{zhan} X. Zhan.
\emph{Sharp link-dimension thresholds for coherent routing of quantum erasure codes}.
\href{https://hexagonmath.org/pdf/2612.02102v2}{Hexagon 2612.02102v2}.

\bibitem{ju} A. Ju.
\emph{Simultaneous-cut rigidity of high-distance code tensors under sparse arithmetic error}.
\href{https://hexagonmath.org/pdf/2612.07876v1}{Hexagon 2612.07876v1}.

\bibitem{diao} Z. Diao.
\emph{The Tensor Spectrum of Stabilizer States and the Failure of Cancellation}.
\href{https://hexagonmath.org/pdf/2612.01744v1}{Hexagon 2612.01744v1}.

\bibitem{diaog} Z. Diao.
\emph{Gaussian Cuts for Finite Group Codes and a Sixteen-Party Separation}.
\href{https://hexagonmath.org/pdf/2612.01834v1}{Hexagon 2612.01834v1}.

\bibitem{rao} X. Rao.
\emph{Euclidean tensor geometry bounds fidelity of post-selected circuits}.
\href{https://arxiv.org/abs/2612.39574v1}{arXiv:2612.39574v1}.

\bibitem{lr} F. Labib and V. Russo.
\emph{Exponential lower bounds on approximate stabilizer rank from planar tensor stability}.
\href{https://arxiv.org/abs/2612.22763}{arXiv:2612.22763}.

\bibitem{potapov} V. N. Potapov.
\emph{Embedding in MDS codes and Latin cubes}.
\href{https://arxiv.org/abs/2109.14962}{arXiv:2109.14962}.

\bibitem{keevash} P. Keevash.
\emph{The existence of designs II}.
\href{https://arxiv.org/abs/1802.05900}{arXiv:1802.05900}.

\bibitem{gao} J. Gao.
\emph{Quantum union bounds for sequential projective measurements}.
\href{https://arxiv.org/abs/1410.5688}{arXiv:1410.5688}.

\bibitem{ov} R. O'Donnell and R. Venkateswaran.
\emph{The Quantum Union Bound made easy}.
\href{https://www.cs.cmu.edu/~odonnell/papers/quantum-union-bound.pdf}{Author's copy}.
\end{thebibliography}
\end{document}